\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{5025cacba57f6a2e87ec6ef2f713b1284f3c112f362acbfa9730340013e9790e}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Zd}{\mathbb Z[1/2]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\lone}[1]{\lVert #1\rVert_1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\fl}[1]{\lfloor #1\rfloor}

\newcommand{\UT}{\mathrm{UT}_3(\mathbb Z)}
\newcommand{\dW}{d_W}
\newcommand{\emb}[3]{P_{#1}(#2,#3)}
\newcommand{\embf}[3]{P(#1,#2,#3)}
\newcommand{\XS}{X_S}
\newcommand{\ltwo}[1]{\ell_2(#1)}
\newcommand{\cX}[2]{c_{#1}(B_{#2})}

\newcommand{\Gd}{G_d}
\newcommand{\hA}[2]{A_{#1}(#2)}
\newcommand{\Zc}[1]{Z(#1)}
\newcommand{\dil}[1]{\delta_{#1}}
\newcommand{\pprod}[1]{[#1]}
\newcommand{\plen}[1]{\abs{#1}}
\newcommand{\ibox}[1]{\mathrm{Box}_{#1}}
\newcommand{\jm}{j}
\newcommand{\Hny}{\mathbb H}

\newcommand{\LL}{L^2(G)}
\newcommand{\bump}{\psi}
\newcommand{\Tr}[2]{T_{#1,#2}}
\newcommand{\Uv}[1]{U_{#1}}
\newcommand{\HK}[1]{H_{#1}}
\newcommand{\PK}[2]{p_{#1}(#2)}
\newcommand{\VK}[2]{V_{#1}(#2)}
\newcommand{\en}[1]{\mathcal E(#1)}
\newcommand{\Ez}{\mathcal E_0}
\newcommand{\blk}[3]{\lvert #1\rvert_{#2,#3}}
\newcommand{\Gram}{\mathsf G}
\newcommand{\chol}{\mathsf R}
\newcommand{\kB}{B_{\mathrm{ker}}}

\newcommand{\Uf}{\mathcal U}
\newcommand{\Ulim}{\lim_{\mathcal U}}
\newcommand{\Fol}[1]{F_{#1}}
\newcommand{\syn}[3]{S_{#1,#2}#3}
\newcommand{\mass}[1]{\ell(#1)}
\newcommand{\Ynorm}[1]{Y(#1)}
\newcommand{\Et}[1]{E_t(#1)}
\newcommand{\Rmin}{\mathcal R}
\newcommand{\gw}[1]{\rho_{#1}}
\newcommand{\Lam}{\Lambda}
\newcommand{\lam}{\lambda}
\newcommand{\compl}[1]{\widehat{#1}}
\newcommand{\mesh}{\eta}
\newcommand{\hpart}[1]{\mathrm{hp}(#1)}

\DeclareMathOperator{\id}{id}

\title{Arbitrarily slow divergence of Heisenberg word-ball distortion in reflexive Banach spaces}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Slow divergence of Heisenberg word-ball distortion}

\hypersetup{
  pdftitle={Arbitrarily slow divergence of Heisenberg word-ball distortion in reflexive Banach spaces},
  pdfauthor={Yifeng Li},
  pdfsubject={For every function omega from N to R tending to infinity there is a separable reflexive l2-sum X of finite-dimensional real normed spaces such that the word balls B\_N of UT\_3(Z) with the generators I+E\_12, I+E\_23 and their inverses satisfy: for every real D and all sufficiently large N no map of B\_N into X has distortion at most D, and for all sufficiently large N some map of B\_N into X has distortion at most omega(N); this gives a negative answer to Question 14 of Naor and Young for the three-dimensional discrete Heisenberg group},
  pdfkeywords={Heisenberg group, word metric, bi-Lipschitz distortion, reflexive Banach spaces, l2-sums, ultraproducts, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We give a negative answer to Question~14 of Naor and Young for the three-dimensional discrete
Heisenberg group by showing that the distortion of its word balls in a separable reflexive Banach
space can diverge arbitrarily slowly. Let $B_N$ be the closed ball of radius $N$ about the identity
in $\UT$ with the word metric for $I+E_{12}$, $I+E_{23}$ and their inverses. For every function
$\omega\colon\N\to\R$ tending to infinity we construct an $\ell_2$-sum $X$ of finite-dimensional
real normed spaces such that for every real $D$ and all sufficiently large $N$ no map of $B_N$ into
$X$ has distortion at most $D$, while for all sufficiently large $N$ some map of $B_N$ into $X$ has
distortion at most $\omega(N)$; thus $\cX XN\to\infty$ and $\cX XN\le\omega(N)$ for all sufficiently
large $N$. In particular there is one such space into which the whole group does not embed
bi-Lipschitzly and in which, for every $\theta>0$, all sufficiently large balls embed with distortion
at most $(\log N)^\theta$. The lower bound combines a linearisation of smooth functions of
derivative pairings, uniform in the number of scales, with a procedure that converts uniformly
Lipschitz tail maps preserving central distances into finite-dimensional $\ell_1$ maps preserving
those distances. Every numbered statement of this paper is formalised in Lean~4.
\end{abstract}


\section{Introduction and main results}\label{sec:intro}

Let $\Gamma=\UT$ carry the word metric $\dW$ for $a=I+E_{12}$, $b=I+E_{23}$ and their inverses,
and let $B_N$ be the closed ball of radius $N$ about the identity (\cref{sec:defs}). Naor and
Young ask \cite[p.~185, Question~14; arXiv version, p.~10]{NY18} whether for every Banach space
$X$ into which the three-dimensional discrete Heisenberg group does not embed bi-Lipschitzly there
is $\theta(X)>0$ such that every embedding of the $n$-ball into $X$ has distortion at least
$(\log n)^{\theta}$. Their footnote~1 \cite[p.~184]{NY18} restricts the discussion to this group ($k=1$), while the ball
symbol of their \S1.2 \cite[p.~177]{NY18} denotes balls of the five-dimensional group; we take the
class and the balls in the footnote's three-dimensional setting. Before the question Naor and Young report,
citing Ostrovskii, that $X$ belongs to the class if and only if the distortion of the balls
diverges; Ostrovskii's theorem \cite[arXiv version, Theorem~1.2, p.~2]{Ost12} states that a locally finite
metric space whose finite subsets embed into $X$ with a common distortion bound embeds
bi-Lipschitzly into $X$, and gives no rate.

We answer the question negatively. As in \cref{sec:defs}, $\emb XND$ asks for one map
$f\colon\Gamma\to X$ and one scale $c>0$, fixed before the two points, with
$c\,\dW(g,h)\le\nrm{f(g)-f(h)}\le Dc\,\dW(g,h)$ for $g,h\in B_N$; block families and their
$\ell_2$-sums $\XS$ are those of \cref{sec:defs}.

\begin{theorem}\label{thm:main}
For every function $\omega\colon\N\to\R$ with $\omega(N)\to+\infty$ there is a block family $S$
such that $\XS$ is separable and reflexive, for every $D\in\R$ the property $\emb{\XS}ND$ fails for
all sufficiently large $N$, and $\emb{\XS}N{\omega(N)}$ holds for all sufficiently large $N$.
\end{theorem}

For a normed additive commutative group $X$ and $N\in\N$ put
$\cX XN=\inf\{D\in\R:D\ge1,\ \emb XND\}\in[0,\infty]$ with $\inf\emptyset=\infty$, reading a real
$t$ in $[0,\infty]$ as $\max(t,0)$. If $\omega(N)\to+\infty$, for every $D\in\R$ the property
$\emb XND$ fails for all sufficiently large $N$ and $\emb XN{\omega(N)}$ holds for all sufficiently
large $N$, then $N\mapsto\cX XN$ is nondecreasing, $\cX XN<\infty$ for every $N$, $\cX XN\to\infty$
and $\cX XN\le\omega(N)$ for all sufficiently large $N$. Applying \cref{thm:main} to
$N\mapsto\sqrt{\max\{\omega(N),0\}}$ and \cref{lem:geometry}(d) gives a block family $S$ with the
properties of \cref{thm:main} for $\omega$ such that $\cX{\XS}N<\infty$ for every $N$ and, with the
real value of $\cX{\XS}N$, $\cX{\XS}N/\omega(N)\to0$.

\begin{corollary}\label{cor:log}
There is a block family $S$ such that $\XS$ is separable and reflexive, for every
$f\colon\Gamma\to\XS$ and every $D\in\R$, $f$ does not have distortion at most $D$ on $\Gamma$, and
for all $\theta>0$ and $\kappa>0$ and all sufficiently large $N$ there is $D\in\R$ with
$D<\kappa(\log N)^\theta$ and $\emb{\XS}ND$.
\end{corollary}

\begin{theorem}\label{thm:blocks}
There is $C_1>0$ such that for every $N_\bullet\colon\N\to\N$ and every $D_\bullet\colon\N\to\R$
with $D_k\ge1$ for all $k$ and $D_k\to+\infty$ there is a block family $S$ such that
$\emb{\XS}N{C_1D_k}$ holds for all $k,N\in\N$ with $N\le N_k$, and for every $D\in\R$ the
property $\emb{\XS}ND$ fails for all sufficiently large $N$.
\end{theorem}

For such $N_\bullet$ and $D_\bullet$ the family $S(N_\bullet,D_\bullet)$ of \cref{def:blockseq} is
such a family, with $C_1=12L$ (\cref{lem:upper}(d) and the proof of \cref{thm:blocks}). Its $k$-th block lies in the Hilbert sum of $N_k+1$ copies of $\LL$,
one for each dyadic scale, with the norm dual to the functionals $a$ satisfying
$\nrm a^2+\sum_{i<2}(\ip a{\VK iy}/D_k)^2\le1$ for all $y\in G$.

The construction also builds on the dyadic evaluation spaces of
\cite[batch B0197, R0539]{clarelab2026math}, introduced to distinguish the Banach-space exclusion
classes of Heisenberg groups of different dimensions. That work uses simultaneous $L^2$
coefficient and horizontal-gradient bounds, a Hilbert-plus-measure lift, uniform kernel
comparisons and lifts of monomials in derivative pairings. Here we introduce a scale-independent
parameter in a quadratic dual norm. A uniform smooth functional calculus, followed by rigidity of
minimal pairs and recovery of central distances, allows us to exclude arbitrary embeddings into
the entire sum while prescribing its upper distortion bounds.

Zhang and Yang \cite[\S\S2--3, pp.~3--5, and \S12, p.~12]{ZY27} also use an $\ell_2$-sum of finite-dimensional
evaluation spaces. Their coefficient norm and interpolation argument give uniform cotype~2 and
bounded distortion of the whole group, which embeds into their sum by Ostrovskii's theorem; they
note \cite[\S15, p.~15]{ZY27} that their argument yields no lower bound $(\log n)^{\theta(X)}$ as
asked in Question~14. Our parametrised norms serve a different purpose, namely to force divergence
of the ball distortions in the sum.

Under additional hypotheses on the target, lower rates are proved. Austin, Naor and Tessera prove
that, up to a constant factor, the distortion of $B_n$ is at least
$(\log n/\log\log n)^{1/p}/K_p(X)$ for $n\ge4$ if $X$ satisfies inequality~(4) of \cite{ANT13}
with $p\ge2$, $K_p(X)$ being the infimum of the constants in it \cite[arXiv version, Theorem~1.3, p.~3]{ANT13},
and Lafforgue and Naor prove the bound $(\log n)^{1/q}$, up to a factor depending on $\eta$, if
$0<\eta<1$, $q\ge2$ and the modulus of convexity satisfies
$\delta_X(\varepsilon)\ge(\eta\varepsilon)^q$ for $0<\varepsilon<1$
\cite[arXiv version, Corollary~1.2, p.~3]{LN14}. Cheeger and Kleiner proved almost-everywhere infinitesimal
collapse in the central direction for Lipschitz maps from the real Heisenberg group into $L_1$
\cite[Theorem~1.2, p.~1351]{CK10}, and deduced that no metric space quasi-isometric to it embeds bi-Lipschitzly into $L_1$
\cite[Corollary~1.5, p.~1351]{CK10}. Cheeger, Kleiner and Naor obtained a quantitative
central-compression estimate \cite[arXiv version, Theorem~1.1, p.~4]{CKN11}. Naor and Young determined the sharp
order $c_{\ell_1}(B_n)\asymp(\log n)^{1/4}$ for $n\ge2$ \cite[arXiv version, Theorem~1.6, p.~6]{NY22}. Liu proves
$c_{A^*}(B_n)\gtrsim\sqrt{\log\log n}$ for all sufficiently large $n$ for the dual $A^*$ of every
$C^*$-algebra $A$ \cite[Theorem~1.1, p.~1]{LiuVertical}
and, in the Schatten classes, with $n\ge2$, $m=\log(2n)$ and $1\le p\le2$, the bound
$c_{S_p}(B_n)\gtrsim\max\{m^{1/4},(p-1)^{1/4}\sqrt m\}$ \cite[Theorem~1.1, p.~1]{Liu29}, with the
matching upper bound in \cite[Theorem~1.3, p.~5]{Liu31}. \Cref{thm:main} shows that exclusion of
the group alone forces no rate, even in a separable reflexive space.

The lower half of \cref{thm:blocks} carries the proof. Suppose $\emb{\XS}N{L_0}$ for every $N$. It
suffices to recover, on every finite set of dyadic points and with constants independent of the
set, the distances of points with equal horizontal projection in a finite-dimensional $\ell_1$
space (\cref{def:central}): appending the horizontal coordinates (\cref{lem:completion}) then
contradicts the finite $\ell_1$ obstruction (\cref{lem:dual}), which is uniform in the dimension.
The recovery averages twice over dyadic similarities along an ultrafilter (\cref{lem:average}). We
first project onto a fixed finite head and replace its block norms by equivalent Hilbert norms.
The comparison constant may depend on the head, which suffices for horizontal rigidity
(\cref{lem:rigid}) to eliminate its contribution to central pairs and leaves a tail system
(\cref{prop:tail}(i), \cref{sec:tails}). On the tail system, central pairs are seen along
horizontal paths through minimal decompositions of block vectors (\cref{sec:lifts}), and testing
with finitely many vectors on a grid gives a map into $\ell_1$. Each coordinate is a weighted sum
over a list of values of a smooth function of finitely many derivative pairings.
\Cref{prop:linear} (\cref{sec:blocks}, proved in \cref{sec:linear}) replaces the function in each
summand by a single pairing, with uniform error $C/D$ before multiplication by the weight. As
$D_k\to+\infty$, one level chosen after the finite set gives constants fixed before it
(\cref{prop:tail}(ii), \cref{sec:recover}). \Cref{sec:finish} completes \cref{thm:blocks} and
proves \cref{thm:main,cor:log}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0207}{\texttt{B0207}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:main} is the result
\texttt{R0565}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0078/lean}{\texttt{papers/P0078/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Word balls and dyadic paths}\label{sec:defs}

The natural numbers $\N$ contain $0$, logarithms are natural, and $1/0=0$.

We write an element of $\Gamma=\UT$ as the triple $(p,q,r)\in\Z^3$ of its entries in the positions
$12$, $23$ and $13$, so that $(p,q,r)(p',q',r')=(p+p',\,q+q',\,r+r'+pq')$, $1=(0,0,0)$ and
$(p,q,r)^{-1}=(-p,-q,-r+pq)$. Put $a=(1,0,0)=I+E_{12}$, $b=(0,1,0)=I+E_{23}$, $z=(0,0,1)$ and
$(s_0,s_1,s_2,s_3)=(a,a^{-1},b,b^{-1})$. For $g,h\in\Gamma$ the \emph{word distance} $\dW(g,h)$ is
the least $n\in\N$ for which there is a word $w=(w_0,\dots,w_{n-1})\in\{0,1,2,3\}^n$ with
$g\,s_{w_0}\cdots s_{w_{n-1}}=h$; the set of such $n$ is nonempty by \cref{lem:geometry}(b). For
$N\in\N$ the \emph{word ball} is $B_N=\{g\in\Gamma:\dW(1,g)\le N\}$. Let $G=\R^3$ with the product
and inverse
\[
(u,v,w)(s,t,z)=(u+s,\,v+t,\,w+z+ut),\qquad (u,v,w)^{-1}=(-u,-v,-w+uv),
\]
and identity $0$. For $x=(u,v,w)$ put $\pi x=(u,v)$; for $i\in\{0,1\}$ and $t,r\in\R$ put
$\hA0t=(t,0,0)$, $\hA1t=(0,t,0)$, $\Zc t=(0,0,t)$ and $\dil r(u,v,w)=(ru,rv,r^2w)$; and let
$\iota\colon\Gamma\to G$, $\iota(p,q,r)=(p,q,r)$. The \emph{dyadic subgroup} is $\Gd=\Zd^3$, where
$\Zd=\{p/2^e:p\in\Z,\ e\in\N\}$. A \emph{path} is a finite list
$p=((i_0,t_0),\dots,(i_{m-1},t_{m-1}))$ of elements of $\{0,1\}\times\R$; its \emph{product} is
$\pprod p=\hA{i_0}{t_0}\cdots\hA{i_{m-1}}{t_{m-1}}$, with $\pprod p=0$ for the empty list, and its
\emph{length} is $\plen p=\sum_j\abs{t_j}$. For $x,y\in G$ put
\[
d(x,y)=\inf\{\plen p: \pprod p=x^{-1}y\},\qquad \varrho(u,v,w)=\max(\abs u,\abs v,\sqrt{\abs w}),
\]
and for $N\in\N$ let $\ibox N=\{\iota(p,q,r):\abs p,\abs q\le N,\ \abs r\le N^2\}$.

Let $\alpha$ be a set, $d\colon\alpha\times\alpha\to\R$, $Y$ an additive group, $\nu\colon Y\to\R$,
$E\subseteq\alpha$, $f\colon\alpha\to Y$ and $D\in\R$. We say that $f$ has \emph{distortion at
most $D$ on $E$} if there is a real number $c>0$ such that
$c\,d(x,y)\le\nu(f(x)-f(y))\le Dc\,d(x,y)$ for all $x\in E$ and $y\in E$. For a normed additive
commutative group $X$, $f\colon\Gamma\to X$, $E\subseteq\Gamma$, $N\in\N$ and $D\in\R$ we write
$\embf fED$ if $f$ has distortion at most $D$ on $E$ for $d=\dW$ and $\nu=\nrm{\cdot}$, and
$\emb XND$ if $\embf f{B_N}D$ holds for some $f\colon\Gamma\to X$. Equivalently, some
$f\colon B_N\to X$ has distortion at most $D$ on $B_N$, since such a map extends by $0$; and if $N\ge1$, then $\emb XND$
forces $D\ge1$, as $1,a\in B_N$ and $\dW(1,a)=1$. A \emph{block family} $S$ is a sequence
$(E_k)_{k\in\N}$ of finite-dimensional real normed spaces; its \emph{sum} $\XS=\ltwo{E_k}$ is the
space of sequences $x=(x_k)$ with $x_k\in E_k$ and $\nrm x=(\sum_k\nrm{x_k}^2)^{1/2}<\infty$, with this norm. A
real normed space $X$ is \emph{reflexive} if the map $X\to X^{**}$, $x\mapsto(\lambda\mapsto\lambda(x))$,
into the continuous real bidual is surjective.

\begin{lemma}\label{lem:geometry}
\begin{enumerate}[label=(\alph*)]
\item For all $x,y,k\in G$, $r>0$, $i\in\{0,1\}$ and $t\in\R$: $d(x,y)\ge0$, $d(x,x)=0$,
$d(x,y)=d(y,x)$, $d(x,k)\le d(x,y)+d(y,k)$, $d(x,y)=0$ only if $x=y$, $d(kx,ky)=d(x,y)$,
$d(\dil rx,\dil ry)=r\,d(x,y)$, $d(x,x\hA it)=\abs t$ and
$\varrho(x^{-1}y)\le d(x,y)\le10\,\varrho(x^{-1}y)$.
\item The map $\iota$ is an injective homomorphism. For $g,h\in\Gamma$ the set of lengths in the
definition of $\dW(g,h)$ is nonempty, $d(\iota g,\iota h)\le\dW(g,h)\le12\,d(\iota g,\iota h)$, and
$d(\iota g,\iota h)\ge1$ if $g\ne h$. For every $N\in\N$, $\iota(B_N)\subseteq\ibox N$.
\item $\Gd$ is countable, dense in $\R^3$ and closed under products, inverses and the dilations
$\dil{2^e}$, $e\in\Z$. For every finite $K\subseteq\Gd$ there is $e\in\N$ with
$\dil{2^e}(K)\subseteq\iota(\Gamma)$. For $g,h\in\Gd$ there is a path $p$ with all $t_j\in\Zd$,
$g\pprod p=h$ and $\plen p\le14\,d(g,h)$.
\item If $\emb XND$, $M\le N$ and $D\le D'$, then $\emb XM{D'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By induction over the steps, the product $(u,v,w)$ of a path of length $l$ has $\abs u\le\alpha$,
$\abs v\le\beta$ and $\abs w\le\alpha\beta$ for some $\alpha,\beta\ge0$ with $\alpha+\beta=l$, so $\varrho\le d$.
The steps $(0,u),(1,v)$ followed by the commutator
$\hA0s\hA1\sigma\hA0{-s}\hA1{-\sigma}=\Zc{s\sigma}$ with $\tau=w-uv$, $s=\sqrt{\abs\tau}$ and
$\sigma=\tau/s$ reach $(u,v,w)$ with length $\abs u+\abs v+4\sqrt{\abs\tau}\le10\varrho$, as
$\sqrt{\abs\tau}\le\sqrt{\abs w}+(\abs u+\abs v)/2$. The rest follows from $\varrho\le d$ and by
reversing, concatenating, translating and scaling paths.
(b) $\dW\ge d$ as each letter is a step of length one. Conversely, for $k=(p,q,r)\in\Gamma$ first use
$b^qa^p$, reaching $(p,q,0)$. For $r\ne0$ put $n=\abs r$, $m=\fl{\sqrt n}$ and $s=n-m^2$, and append
$[a^m,b^m][a^s,b]$ if $r>0$ and $[b^m,a^m][b,a^s]$ if $r<0$, where $[u,v]=uvu^{-1}v^{-1}$; for $r=0$
append nothing. As $[a^m,b^m]=z^{m^2}=[b^m,a^m]^{-1}$ and $[a^s,b]=z^s=[b,a^s]^{-1}$, the word reaches $k$, and since
$4m+2s+2\le10m$ it has at most
$\abs p+\abs q+10\sqrt{\abs r}\le12\,\varrho(p,q,r)$ letters.
Apply this to $k=g^{-1}h$ and use $\varrho\le d$. Distinct integral points have $\varrho(x^{-1}y)\ge1$, and
$\varrho(\iota g)\le d(\iota1,\iota g)\le N$ on $B_N$.
(c) Dyadic rationals form a countable dense subring, and a common denominator gives $e$. For the
path, use the construction in (a) for $g^{-1}h=(u,v,w)$: if $\tau=0$, omit the commutator;
otherwise choose $k\in\Z$ with $\sqrt{\abs\tau}\le2^k<2\sqrt{\abs\tau}$ and put $s=2^k$,
$\sigma=\tau/2^k$. All steps are dyadic, and the length is at most
$\abs u+\abs v+6\sqrt{\abs\tau}\le14\,d(g,h)$, since $\abs u,\abs v,\sqrt{\abs w}\le d(g,h)$.
(d) Restrict the same map, with the same scale.
\end{proof}

By \cref{lem:geometry}(b),(d), word balls are finite and a failure of $\emb XND$ persists for every
larger $N$. Hence the block family $S$ of \cref{thm:main} can moreover be chosen so that for every
$D\in\R$ some finite subset of $\Gamma$ admits no map into $\XS$ of distortion at most $D$.

In the coordinates of Naor and Young \cite[\S2.1, equation~(21), pp.~187--188]{NY18}, the real
group law is $(x,y,t)*(x',y',t')=(x+x',\,y+y',\,t+t'+(xy'-yx')/2)$ on $\Hny=\R^3$. Let
$\jm(p,q,r)=(p,q,r-pq/2)$. The third coordinate of $\jm(g)*\jm(h)$ is
$r-pq/2+r'-p'q'/2+(pq'-qp')/2=r+r'+pq'-(p+p')(q+q')/2$, so $\jm$ is an injective homomorphism
sending $s_0,s_1,s_2,s_3$ to $(\pm1,0,0),(0,\pm1,0)$ in this order, and by induction on words $\jm$
identifies $\Gamma$ isometrically for the respective word metrics with the set of products of words in
these four letters; its image is $\{(p,q,z+pq/2):p,q,z\in\Z\}$.

For $n\in\N$ and $v\in\R^n$ put $\lone v=\sum_{i<n}\abs{v_i}$. Let $C,c\in\R$ and let $K\subseteq G$
be finite; \emph{$\ell_1$ maps with constants $C,c$ exist on $K$} if there are $n\in\N$ and
$\Psi\colon G\to\R^n$ with $c\,d(x,y)\le\lone{\Psi(x)-\Psi(y)}\le C\,d(x,y)$ for all $x,y\in K$.

By the theorem \texttt{heisenbergBallsDualDistortion} of batch \texttt{B0207}, for every $D\in\R$
there is $N\in\N$ such that for every complex $C^*$-algebra $A$, not necessarily unital, no
$f\colon\Gamma\to A^*$ into the complex continuous dual of $A$ has distortion at most $D$ on $B_N$
for $d=\dW$ and the dual norm. Liu states that for finitely generated groups of polynomial growth
that are not virtually abelian the distortion of balls in such duals tends to infinity uniformly in
the algebra \cite[Corollary~1.2, p.~1]{LiuCarnot}. The batch proves nonembedding of $\Hny$ by his norming-column argument \cite[Theorem~1.1, p.~1]{LiuCarnot}, obtains a uniform
finite obstruction by an ultraproduct and transfers it to the lattice by dilation and bounded-error
approximation.

\begin{lemma}\label{lem:dual}
For all $C,c\in\R$ with $C\ge0$ and $c>0$ there is a finite $K\subseteq\Gd$ on which no
$\ell_1$ maps with constants $C,c$ exist.
\end{lemma}

\begin{proof}
The map $v\mapsto\lambda_v$, $\lambda_v(w)=\sum_iv_iw_i$ on $A=\C^n$ with the sup norm, is additive
with $\nrm{\lambda_v}=\lone v$, so the obstruction above with $D=12C/c$ gives $N$ such that no
$f\colon\Gamma\to\R^n$ has distortion at most $12C/c$ on $B_N$ for $d=\dW$ and $\nu=\lone\cdot$.
Take $K=\ibox N\subseteq\Gd$: for $\Psi$ as in the definition, $f=\Psi\circ\iota$ would satisfy
$(c/12)\dW\le c\,d\le\lone{f(g)-f(h)}\le C\,d\le(12C/c)(c/12)\dW$ on $B_N$ by \cref{lem:geometry}(b).
\end{proof}

\section{A block for one radius}\label{sec:blocks}

Translates of a bump at a scale $r$ with $r\le d(x,y)<2r$ have disjoint supports, so the scales $2^e$,
$e\le K$, detect every distance in $[1,2^{K+1})$; the norm of \cref{def:blocknorm} makes the map
$D$-Lipschitz for every $K$, and one summand embeds every ball of radius at most $N_k$ with distortion
$12LD_k$ (\cref{lem:upper}), the upper half of \cref{thm:blocks}.

\begin{definition}\label{def:bump}
Give $\R^3$ the norm $\nrm w=\max_j\abs{w_j}$ and Lebesgue measure, and let $\LL$ be the real
Hilbert space of square integrable functions on $G=\R^3$. A \emph{test function} is a function
$\R^3\to\R$ of class $C^n$ for every $n$ whose support has closure in $\{\nrm w\le10^{-4}\}$. Fix
the smooth bump $\chi\colon\R^3\to[0,1]$ of \texttt{B0207} (\texttt{mollifierProfile}), equal to $1$
where $\nrm w\le1/20000$ and to $0$ where $\nrm w\ge10^{-4}$. Put
$\bump=\chi/(\int\chi^2)^{1/2}$. For $r>0$ and $x\in G$ put
$\Tr rx\varphi(z)=r^{-2}\varphi(\dil{1/r}(x^{-1}z))$. With $X_0(u,v,w)=(-1,0,-v)$ and
$X_1(u,v,w)=(0,-1,0)$ let $\Uv i\varphi(w)=\varphi'(w)X_i(w)$ for differentiable $\varphi$, so that
$\Uv0=-\partial_u-v\partial_w$ and $\Uv1=-\partial_v$. Put $\en\varphi=(\sum_{i<2}\int(\Uv i\varphi)^2)^{1/2}$,
$\Ez=\sum_{i<2}\int(\Uv i\bump)^2$, $\Gram_{il}=\int\Uv i\bump\,\Uv l\bump$, and let $\chol$ be
the upper triangular matrix with $\chol_{00}=\Gram_{00}^{1/2}$, $\chol_{01}=\Gram_{01}\Gram_{00}^{-1/2}$,
$\chol_{11}=(\Gram_{11}-\Gram_{01}^2/\Gram_{00})^{1/2}$.
\end{definition}

\needspace{8\baselineskip}
\begin{lemma}\label{lem:translates}
Let $\varphi$ be a test function, $r>0$, $x,y\in G$ and $i\in\{0,1\}$.
\begin{enumerate}[label=(\alph*)]
\item $\bump$ and $\Uv i\varphi$ are test functions, $\int\bump^2=1$,
$\int\Tr rx\vartheta_1\,\Tr rx\vartheta_2=\int\vartheta_1\vartheta_2$ for all
$\vartheta_1,\vartheta_2\colon\R^3\to\R$ for which $\vartheta_1\vartheta_2$ is Lebesgue integrable,
and $\Tr rx\varphi\in\LL$.
\item A test function vanishes where $\varrho>1/100$. If $\vartheta\colon\R^3\to\R$ vanishes where
$\varrho>\varepsilon$, then $\Tr rx\vartheta(z)=0$ whenever $d(x,z)>10\varepsilon r$.
\item The map $t\mapsto r\,\Tr r{x\hA it}\varphi$ from $\R$ to $\LL$ has derivative
$\Tr r{x\hA is}\Uv i\varphi$ at every $s\in\R$.
\item $\nrm{\Tr ry\varphi-\Tr rx\varphi}_2\le\en\varphi\,d(x,y)/r$.
\item $\sum_{i,l}v_iv_l\Gram_{il}>0$ for $0\ne v\in\R^2$, $\chol_{00},\chol_{11}>0$ and
$\Gram=\chol^t\chol$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) Use $\chi(0)=1$, that the closed support of $\Uv i\varphi$ is contained in the closed
support of $\varphi$, left invariance of Lebesgue measure with $dz=r^4\,dw$ for $w=\dil{1/r}(x^{-1}z)$,
and, for (b), $\varrho(w)>1/100\Rightarrow\nrm w>10^{-4}$ and $\varrho(\dil{1/r}(x^{-1}z))\ge d(x,z)/(10r)$
(\cref{lem:geometry}(a)). (c) One has
$\Tr r{x\hA it}\varphi=\Tr rx[\varphi(\hA i{-t/r}\,\cdot\,)]$ and $\hA i{-h}w=w+hX_i(w)$ with
$X_i$ constant on this line, so $\abs{\varphi(\hA i{-h}w)-\varphi(w)-h\Uv i\varphi(w)}\le Mh^2$,
$M=\sup\abs{\Uv i\Uv i\varphi}$, vanishing for $\abs h\le1$ unless $\nrm w\le2$. Applied at
$x\hA is$ with $h=t/r$ and multiplied by $r$, this and (a) give the $L^2$ remainder $MV^{1/2}t^2/r$ for $\abs t\le r$, $V$ the
volume of $\{\nrm w\le2\}$. (d) Integrate (c) along the steps of paths, using
$\nrm{\Uv i\varphi}_2\le\en\varphi$. (e) The form is $\int(v_0\Uv0\bump+v_1\Uv1\bump)^2$; if it
vanished, $\bump$ would be constant along $s\mapsto(w_1-sv_0,w_2-sv_1,w_3+s^2v_0v_1/2-sv_0w_2)$,
which reaches first or second coordinate $1$, outside the support; so $\bump=0$, contradicting $\int\bump^2=1$. Then $v=(1,0),(-\Gram_{01},\Gram_{00})$ give $\Gram_{00}>0$
and $\Gram_{00}\Gram_{11}>\Gram_{01}^2$, and $\Gram=\chol^t\chol$ is computed directly.
\end{proof}

\begin{definition}\label{def:blocknorm}
For $K\in\N$ let $\HK K$ be the Hilbert sum of copies of $\LL$ indexed by $e\in\{0,\dots,K\}$, and for
$x\in G$, $i<2$ put $\PK Kx=(2^e\Tr{2^e}x\bump)_{e\le K}$ and $\VK ix=(\Tr{2^e}x\Uv i\bump)_{e\le K}$.
For $D\in\R$, $a\in\HK K$ is \emph{admissible} if $\nrm a^2+\sum_{i<2}(\ip a{\VK iy}/D)^2\le1$ for
every $y\in G$, and $\blk uKD=\sup\{\ip au:a\text{ admissible}\}$ for $u\in\HK K$. Put
$L=\sqrt{2(1+\Ez)}$.
\end{definition}

\begin{definition}\label{def:blockseq}
For $N_\bullet\colon\N\to\N$, $D_\bullet\colon\N\to\R$ and $k\in\N$ let $E_k$ be the span in
$\HK{N_k}$ of the finite set $\{\PK{N_k}x-\PK{N_k}0:x\in\ibox{N_k}\}$ with the norm
$\blk{\cdot}{N_k}{D_k}$ (\cref{lem:upper}(a)). The block family $S(N_\bullet,D_\bullet)$ is
$(E_k)_{k\in\N}$.
\end{definition}

\begin{definition}\label{def:list}
A \emph{list} is a finite sequence $W=((x_1,w_1),\dots,(x_n,w_n))$ with $x_k\in G$ and $w_k\in\R^2$,
where $\R^2$ carries the Euclidean norm. Put $\mass W=\sum_k\nrm{w_k}$ and, for $K\in\N$ and $D\in\R$,
\[
\syn KDW=D^{-1}\sum_{k=1}^n\sum_{i=0}^1 w_{k,i}\,\VK i{x_k}\in\HK K .
\]
Lists are added by concatenation, $cW$ replaces each $w_k$ by $cw_k$, and $W-W'=W+(-1)W'$; on
arrays of lists these operations act coordinatewise (in \texttt{B0207}, $\syn KDW=D^{-1}\,$\texttt{blockSynthesis}$\,K\,W$,
and $\mass W$ is \texttt{listLOneNorm}$\,W$).
\end{definition}

\begin{lemma}\label{lem:primalnorm}
For $K\in\N$, $D\in\R$ and $y\in\HK K$,
\[
\blk y KD=\inf\Bigl\{\bigl(\nrm h^2+\mass W^2\bigr)^{1/2}: h\in\HK K,\ W\text{ a list},\ y=h+\syn KDW\Bigr\}.
\]
\end{lemma}

\begin{proof}
Let $N(y)$ be the infimum on the right; we call its terms \emph{costs}. For $a\in\HK K$ put
$F_a(x)=(\ip a{\VK ix}/D)_{i<2}$, so that $a$ is admissible exactly when $\nrm a^2+\nrm{F_a(x)}^2\le1$
for all $x$. For admissible $a$, $\ip a{h+\syn KDW}=\ip ah+\sum_k\ip{F_a(x_k)}{w_k}\le\nrm a\nrm
h+(1-\nrm a^2)^{1/2}\mass W$, at most the cost by Cauchy--Schwarz in $\R^2$; so $\blk yKD\le N(y)$.
Conversely $N$ is a seminorm with $N\le\nrm\cdot$ (empty list, concatenation, scaling), so the
Hahn--Banach and Riesz theorems give $a\in\HK K$ with $\ip a\cdot\le N$ and $\ip ay=N(y)$; at
$v=a+\syn KD{((x,F_a(x)))}$ this gives $Q=\ip av\le N(v)\le Q^{1/2}$ for $Q=\nrm a^2+\nrm{F_a(x)}^2$,
so $a$ is admissible and $N(y)\le\blk yKD$.
\end{proof}

For $N_\bullet$, $D_\bullet$ as in \cref{def:blockseq}, $S=S(N_\bullet,D_\bullet)$ and $k\in\N$, let
$f_k\colon\Gamma\to\XS$ have the coordinate $\PK{N_k}{\iota g}-\PK{N_k}0$ at $k$ if
$\iota g\in\ibox{N_k}$, the coordinate $0$ there otherwise, and $0$ elsewhere.

\begin{lemma}\label{lem:upper}
Let $K\in\N$ and $D\in\R$.
\begin{enumerate}[label=(\alph*)]
\item $\blk{\cdot}KD$ is a norm on $\HK K$, and
$\blk uKD\le\nrm u\le(1+(K+1)\Ez/D^2)^{1/2}\blk uKD$ for $u\in\HK K$.
\item If $D>0$, then $\blk{\PK Kx-\PK Ky}KD\le D\,d(x,y)$ for all $x,y\in G$.
\item If $D\ge1$ and $1\le d(x,y)<2^{K+1}$, then $d(x,y)\le L\,\blk{\PK Kx-\PK Ky}KD$.
\item If $N_\bullet\colon\N\to\N$, $D_\bullet\colon\N\to\R$, $D_k\ge1$ for every $k$ and
$S=S(N_\bullet,D_\bullet)$, then $\emb{\XS}N{12LD_k}$ for all $k,N\in\N$ with $N\le N_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Admissible vectors have norm at most $1$, include $0$ and are closed under $a\mapsto-a$, so
$0\le\blk uKD\le\nrm u$ and the norm is a seminorm. Put $\beta=(1+(K+1)\Ez/D^2)^{1/2}$; for $D=0$ the
admissible set is the unit ball (as $1/0=0$) and $\beta=1$. For $D\ne0$ each coordinate of $\VK iy$ has
squared norm $\int(\Uv i\bump)^2$ (\cref{lem:translates}(a)), so by Cauchy--Schwarz the ball of radius
$\beta^{-1}$ is admissible, and testing $u/(\beta\nrm u)$ gives $\nrm u\le\beta\blk uKD$.
(b) For admissible $a$, \cref{lem:translates}(c) gives
$\frac{d}{dt}\ip a{\PK K{x\hA it}}=\ip a{\VK i{x\hA it}}\in[-D,D]$; integrate along the steps of
paths from $x$ to $y$ and take the infimum and then the supremum over $a$.
(c) Let $r=2^n\le d(x,y)<2r$, so $n\le K$. By \cref{lem:translates}(b) with $\varepsilon=1/100$
the supports of $\Tr rx\bump$ and $\Tr ry\bump$ lie in $d(x,\cdot)\le r/10$ and
$d(y,\cdot)\le r/10$, which are disjoint, so $w=\PK Kx_n-\PK Ky_n$ has $\nrm w^2=2r^2$. The vector
with coordinate $w/(rL)$ at $n$ and $0$ elsewhere has squared norm $1/(1+\Ez)$, hence is admissible
by the estimate in (a) applied to one coordinate, as $D\ge1$, and pairs with $\PK Kx-\PK Ky$ to $2r/L>d(x,y)/L$.
(d) Let $K=N_k$, $c=1/(12L)$ and $f=f_k$. For $g,h\in B_N\subseteq B_K$,
$\iota g,\iota h\in\ibox K$ by \cref{lem:geometry}(b), so
$\nrm{f(g)-f(h)}=\blk{\PK K{\iota g}-\PK K{\iota h}}K{D_k}\le D_k\dW(g,h)$ by (b) and
\cref{lem:geometry}(b). If $g\ne h$, then
$1\le d(\iota g,\iota h)\le\dW(1,g)+\dW(1,h)\le2N_k<2^{N_k+1}$, and (c) with $\dW\le12d$ gives
$c\,\dW(g,h)\le\nrm{f(g)-f(h)}$.
\end{proof}

In \cref{sec:recover} each coordinate of the map into $\ell_1$ is a weighted sum of values of a
smooth function of pairings $D^{-1}\ip{a_k}{\VK{d_k}x}$; the next proposition, proved in
\cref{sec:linear}, replaces the function by one pairing with $\nrm b$ independent of $K$ and $D$. On $\R^n$ we use $\nrm v_\infty=\max_{k<n}\abs{v_k}$; we give
$\R^0=\{0\}$ its zero norm, and interpret all empty sums as zero. For differentiable
$F\colon\R^n\to\R$, $F'(v)$ is the derivative at $v$ and $F''(v)$ that of $v\mapsto F'(v)$, both
with the operator norms for this norm.

\needspace{12\baselineskip}
\begin{proposition}\label{prop:linear}
Let $n\in\N$, let $F\colon\R^n\to\R$ be of class $C^2$ with $F(0)=0$, and let $\gamma_1,\gamma_2\in\R$
satisfy $\nrm{F'(v)}\le\gamma_1$ and $\nrm{F''(v)}\le\gamma_2$ for all $v\in\R^n$. For every
$M\ge0$ there is $C\ge0$ with the following property. For all $K\in\N$ and $D\in\R$ with $D\ge1$,
all $a_0,\dots,a_{n-1}\in\HK K$ and $d_0,\dots,d_{n-1}\in\{0,1\}$ with $\nrm{a_k}\le M$ for every
$k$, and every $j\in\{0,1\}$, there is $b\in\HK K$ with $\nrm b\le C$ such that for every $x\in G$
\[
\Bigl\lvert \frac{\ip b{\VK jx}}D-F\Bigl(\Bigl(\frac{\ip{a_k}{\VK{d_k}x}}D\Bigr)_{k<n}\Bigr)\Bigr\rvert\le\frac CD
\qquad\text{and}\qquad
\Bigl\lvert\frac{\ip b{\VK{j'}x}}D\Bigr\rvert\le\frac CD\quad\text{for every }j'\ne j .
\]
\end{proposition}

\section{Similarities and removal of a finite head}\label{sec:tails}

This section states the two recovery propositions, \cref{prop:tail}(i) and (ii), and proves the
first; (ii) is proved in \cref{sec:recover}, with the preparations of \cref{sec:lifts,sec:linear}.

\begin{definition}\label{def:tail}
A \emph{similarity} is a pair $\sigma=(x,k)\in G\times\Z$; it acts by $\sigma g=x\,\dil{2^k}g$, and
$(x,k)(y,l)=(x\,\dil{2^k}y,\,k+l)$ satisfies $(\sigma\tau)g=\sigma(\tau g)$. By
\cref{lem:geometry}(a), $d(\sigma g,\sigma h)=2^kd(g,h)$. For $m\in\N$ let
\[
\Fol m=\bigl\{\bigl((a/2^m,\,b/2^m,\,c/4^m),\,e\bigr):\ a,b,c\in\Z,\ \abs a,\abs b\le8^m,\
\abs c\le64^m,\ e\in\N,\ e<m\bigr\}.
\]
Fix $N_\bullet\colon\N\to\N$ and $D_\bullet\colon\N\to\R$. For $n,r\in\N$ let $\mathcal T_{n,r}$ be
the $\ell_2$-sum over $j<r$ of the spaces $(\HK{N_{n+j}},\blk{\cdot}{N_{n+j}}{D_{n+j}})$, and let
$\mathcal H_n$ be the $\ell_2$-sum over $k<n$ of the Hilbert spaces $\HK{N_k}$. For
$S=S(N_\bullet,D_\bullet)$ and $y\in\XS$ put $\mathrm{tail}_{n,r}(y)=(y_{n+j})_{j<r}\in\mathcal T_{n,r}$
and $\mathrm{head}_n(y)=(y_k)_{k<n}\in\mathcal H_n$. A \emph{tail system} for $N_\bullet,D_\bullet$
consists of $r_m\in\N$, maps $f_m\colon G\to\mathcal T_{m,r_m}$, finite sets $K_m\subseteq G$
($m\in\N$) and a real $c_0>0$, its \emph{constant}, such that $0\in K_m$ for every $m$, every
$g\in\Gd$ lies in $K_m$ for all sufficiently large $m$, and for all $m$, $u\in\Fol m$ and
$g,h\in K_m$,
\[
\nrm{f_m(ug)-f_m(uh)}\le d(ug,uh),\qquad
\pi g=\pi h\ \Longrightarrow\ c_0\,d(ug,uh)\le\nrm{f_m(ug)-f_m(uh)}.
\]
\end{definition}

\begin{definition}\label{def:central}
Let $C,c\in\R$ and let $K\subseteq G$ be finite. \emph{Central $\ell_1$ maps with constants $C,c$
exist on $K$} if there are $n\in\N$ and $\Phi\colon G\to\R^n$ such that for all $x,y\in K$,
$\lone{\Phi(x)-\Phi(y)}\le C\,d(x,y)$, and $c\,d(x,y)\le\lone{\Phi(x)-\Phi(y)}$ whenever
$\pi x=\pi y$.
\end{definition}

\begin{proposition}\label{prop:tail}
Let $N_\bullet\colon\N\to\N$ and $D_\bullet\colon\N\to\R$ be arbitrary, and let
$S=S(N_\bullet,D_\bullet)$.
\begin{enumerate}[label=(\roman*)]
\item If $L_0\in\R$, $L_0\ge1$ and $\emb{\XS}N{L_0}$ holds for every $N\in\N$, then there is a tail
system for $N_\bullet,D_\bullet$ with constant $1/(24L_0)$.
\item For every tail system for $N_\bullet,D_\bullet$, if $D_k\to+\infty$, then there are
$C,c\in\R$ with $C\ge0$ and $c>0$ such that central $\ell_1$ maps with constants $C,c$ exist on
every finite set $K\subseteq\Gd$.
\end{enumerate}
\end{proposition}

\begin{definition}\label{def:ultra}
Fix once and for all a free ultrafilter $\Uf$ on $\N$ and, for every similarity $\sigma$ and every
$m\in\N$, a permutation $\varpi_{m,\sigma}$ of $\Fol m$ as furnished by \cref{lem:average}(a). The
\emph{ultraproduct} $\prod_\Uf Y_m$ of real normed spaces is formed as usual from bounded sequences
$y=(y_m)$, with $\nrm{[y]}=\Ulim\nrm{y_m}$; it is an inner product space with
$\ip{[y]}{[y']}=\Ulim\ip{y_m}{y'_m}$ if all $Y_m$ are, and linear isometries $P_m$ induce the
norm-preserving linear map $[y]\mapsto[(P_my_m)]$.

\emph{Averaging data} consist of finite sets $J_m$, real normed spaces $Z_{m,j}$ ($j\in J_m$), the
$\ell_2$-sums $Y_m$ of $(Z_{m,j})_{j\in J_m}$, maps $f_m\colon G\to Y_m$, finite sets $K_m\subseteq G$
and a real $L\ge0$ such that $0\in K_m$ for every $m$, every $g\in\Gd$ lies in $K_m$ for all
sufficiently large $m$, and $\nrm{f_m(ug)-f_m(uh)}\le L\,d(ug,uh)$ for all $m$, $u\in\Fol m$ and
$g,h\in K_m$. Let $\widetilde Y_m$ be the $\ell_2$-sum of $Z_{m,j}$ over $(u,j)\in\Fol m\times J_m$.
The \emph{averaged vector} $a_m(g)\in\widetilde Y_m$ is $0$ if $g\notin K_m$, and for $g\in K_m$ it
has the rows
\[
a_m(g)_u=\card{\Fol m}^{-1/2}\,2^{-e}\bigl(f_m(ug)-f_m(u0)\bigr)\in Y_m,\qquad u=(x,e)\in\Fol m.
\]
The \emph{averaged map} is $b(g)=[(a_m(g))_m]\in\prod_\Uf\widetilde Y_m$ (the sequence is bounded by
\cref{lem:average}(b)). As $\Fol0=\varnothing$, $a_0(g)$ is the zero vector of the empty sum;
identities involving the normalised rows are used only for $m\ge1$.
\end{definition}

The averaging is related to the construction of Naor and Peres by F{\o}lner averages along a free
ultrafilter and an ultraproduct in the proof of \cite[arXiv version, Theorem~9.1, pp.~34--35]{NP11}, and to the
averaging over balls along an ultrafilter in \cite[arXiv version, equation~(66), p.~18]{ANT13}.

\begin{lemma}\label{lem:average}
Let averaging data be given as in \cref{def:ultra}, with averaged vectors $a_m$ and averaged map $b$.
\begin{enumerate}[label=(\alph*)]
\item For every similarity $\sigma=(x,k)$ with $x\in\Gd$ there are $C\ge0$ and $m_0\in\N$ such that
$m\,\card{\{u\in\Fol m:u\sigma\notin\Fol m\}}\le C\,\card{\Fol m}$ for all $m\ge m_0$. For every
similarity $\sigma$ and every $m$ there is a permutation $\varpi_{m,\sigma}$ of $\Fol m$ with
$\varpi_{m,\sigma}(u)=u\sigma$ whenever $u\sigma\in\Fol m$.
\item $\nrm{a_m(g)}\le L\,d(g,0)$ for all $m$ and $g\in G$, and $\nrm{b(g)-b(h)}\le L\,d(g,h)$ for
all $g,h\in\Gd$.
\item Let $g,h\in\Gd$ and $c\ge0$. If for all sufficiently large $m$ every $u\in\Fol m$ satisfies
$c\,d(ug,uh)\le\nrm{f_m(ug)-f_m(uh)}$, then $c\,d(g,h)\le\nrm{b(g)-b(h)}$.
\item Let $T_\sigma$ be the map of $\prod_\Uf\widetilde Y_m$ induced by the linear isometries
$v\mapsto(v_{(\varpi_{m,\sigma}(u),j)})_{(u,j)}$ of $\widetilde Y_m$, with the permutations fixed in
\cref{def:ultra}. For every similarity $\sigma=(x,k)$ with $x\in\Gd$ and all $g,h\in\Gd$,
\[
b(\sigma g)-b(\sigma h)=2^k\,T_\sigma\bigl(b(g)-b(h)\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $c_*=\ceil{\abs{x_1}}+\ceil{\abs{x_2}}+\ceil{\abs{x_3}}$ for $x=(x_1,x_2,x_3)$ and choose
$m_0\ge1$ with $\dil{2^{m_0}}x\in\iota(\Gamma)$ (\cref{lem:geometry}(c)). As $\dil2$ preserves integral
triples, for $m\ge m_0$ and $u=((a/2^m,b/2^m,c/4^m),e)\in\Fol m$ the triple
$\dil{2^{m+e}}x=(s_1,s_2,s_3)$ is integral with $\abs{s_1},\abs{s_2}\le c_*4^m$ and
$\abs{s_3}\le c_*16^m$, and the law of $G$ gives
\[
u\sigma=\bigl(((a+s_1)/2^m,\,(b+s_2)/2^m,\,(c+s_3+as_2)/4^m),\,e+k\bigr),\qquad
\abs{s_3+as_2}\le2c_*32^m .
\]
So $u\sigma\in\Fol m$ unless $\abs a$ or $\abs b$ exceeds $8^m-c_*4^m$, $\abs c$ exceeds
$64^m-2c_*32^m$, or $e+k\notin[0,m)$. Since $\Fol m$ is the product of the ranges of $a,b,c,e$, these
four exceptions have proportions at most $c_*2^{-m}$, $c_*2^{-m}$, $2c_*2^{-m}$ and $\abs k/m$ in
$\Fol m$, and $m\le2^m$ shows that $C=4c_*+\abs k$ works. The map $u\mapsto u\sigma$ is injective,
since $(x',e')\sigma$ determines $e'$ and then $x'$, so its restriction to the $u$ with
$u\sigma\in\Fol m$ extends to a permutation of $\Fol m$.

(b) For $g,h\in K_m$ and $u=(x,e)\in\Fol m$ the rows satisfy
\[
\nrm{a_m(g)_u-a_m(h)_u}=\card{\Fol m}^{-1/2}2^{-e}\nrm{f_m(ug)-f_m(uh)}\le\card{\Fol m}^{-1/2}L\,d(g,h),
\]
using $d(ug,uh)=2^ed(g,h)$; summing squares gives $\nrm{a_m(g)-a_m(h)}\le L\,d(g,h)$. Taking
$h=0$ gives the first bound on $K_m$ (off $K_m$ it is trivial), and the second follows along $\Uf$,
as $g,h\in\Gd$ lie in $K_m$ for all large $m$.

(c) For all large $m$ we have $m\ge1$, $g,h\in K_m$ and the hypothesis, so every row of
$a_m(g)-a_m(h)$ has norm at least $\card{\Fol m}^{-1/2}c\,d(g,h)$; sum squares and pass to the limit.

(d) Put $\rho=2^k$ and $B_*=2L\rho\,d(g,h)$, take $C,m_0$ from (a), and let $m\ge\max(m_0,1)$ be so
large that $g,h,\sigma g,\sigma h\in K_m$ ($\sigma g,\sigma h\in\Gd$ by \cref{lem:geometry}(c)). In
$\Xi_m=a_m(\sigma g)-a_m(\sigma h)-\rho\,(a_m(g)-a_m(h))_{(\varpi_{m,\sigma}(\cdot),\cdot)}$ the row at
$u=(x',e)$ vanishes if $u\sigma\in\Fol m$, since then $\varpi_{m,\sigma}(u)=u\sigma$ has second entry
$e+k$, $(u\sigma)g=u(\sigma g)$ and $\rho2^{-(e+k)}=2^{-e}$; by the row estimate in (b) and
$d(\sigma g,\sigma h)=\rho\,d(g,h)$, every other row has norm at most $\card{\Fol m}^{-1/2}B_*$. By (a),
$\nrm{\Xi_m}^2\le\card{\{u:u\sigma\notin\Fol m\}}\,\card{\Fol m}^{-1}B_*^2\le CB_*^2/m\to0$, so the
class of $(a_m(\sigma g)-a_m(\sigma h))_m$ is $\rho$ times the class of the permuted sequence, which
is $T_\sigma(b(g)-b(h))$.
\end{proof}

By \cref{lem:average}(d) every dyadic subdivision of a horizontal segment is an equality case of the
triangle inequality, which in a Hilbert space forces equal increments; in \cref{sec:lifts} the
argument runs through the minimal pair of \cref{lem:primal}, which is additive on equality
cases and positively homogeneous (\cref{lem:primal}(c)), and $R$ below is assumed to be additive and homogeneous only in these cases. As its
mass coordinates are nonnegative, (a) is stated for $t>0$, and a step with $t<0$ is lifted by
reversing it, which changes the sign of the Hilbert part and keeps the mass.

\begin{lemma}\label{lem:rigid}
Let $Y$ be a real normed space, $P$ a real inner product space, $b\colon G\to Y$, $R\colon Y\to P$,
$T_\sigma\colon Y\to Y$ and $T'_\sigma\colon P\to P$ for every similarity $\sigma$, and $L\in\R$.
Assume: $\nrm{b(g)-b(h)}\le L\,d(g,h)$ for $g,h\in\Gd$; $b(\sigma g)-b(\sigma h)=2^kT_\sigma(b(g)-b(h))$
for every similarity $\sigma=(x,k)$ with $x\in\Gd$ and all $g,h\in\Gd$; and for all $\sigma$,
$y,y'\in Y$, $p,p'\in P$ and $c\in\R$: $\nrm{T_\sigma y}=\nrm y$, $\nrm{Ry}=\nrm y$,
$R(y+y')=Ry+Ry'$ if $\nrm{y+y'}=\nrm y+\nrm{y'}$, $R(cy)=cRy$ if $c>0$, $R(T_\sigma y)=T'_\sigma(Ry)$,
$T'_\sigma(cp)=cT'_\sigma p$, $\nrm{T'_\sigma p-T'_\sigma p'}=\nrm{p-p'}$; and $R$ is continuous. Put
$\Delta_i(g,t)=b(g\hA it)-b(g)$.
\begin{enumerate}[label=(\alph*)]
\item For $g\in\Gd$, $i\in\{0,1\}$ and $t\in\Zd$ with $t>0$, $R\Delta_i(g,t)=t\,R\Delta_i(0,1)$.
\item If $P=Y$ and $Ry=y$ for every $y$, then $\Delta_i(g,t)=t\,\Delta_i(0,1)$ for all $g\in\Gd$,
$i\in\{0,1\}$ and $t\in\Zd$, and $b(x\Zc w)=b(x)$ for all $x\in\Gd$ and $w\in\Zd$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Equivariance for $\sigma=(g,e)$, $e\in\Z$, at the points $\hA i1$ and $0$ gives
$\Delta_i(g,2^e)=2^eT_\sigma\Delta_i(0,1)$, hence $\nrm{\Delta_i(g,2^e)}=2^e\nrm{\Delta_i(0,1)}$ for
every $g\in\Gd$. Since $\hA is\hA it=\hA i{s+t}$, the increments telescope:
$\sum_{k<a}\Delta_i(g\hA i{kh},h)=\Delta_i(g,ah)$ for $a\in\N$ and $h\in\R$.

Let $m,l\in\N$, $h=2^{-m}$, $J=2^{m+l}$ and $y_k=\Delta_i(g\hA i{kh},h)$. Every $y_k$ has norm
$h\nrm{\Delta_i(0,1)}$, and $\sum_{k<J}y_k=\Delta_i(g,2^l)$ has norm
$2^l\nrm{\Delta_i(0,1)}=\sum_{k<J}\nrm{y_k}$. Equality in the triangle inequality for the whole sum
gives equality for every subsum over $I\subseteq\{0,\dots,J-1\}$, because
$\nrm{\sum_{k<J}y_k}\le\nrm{\sum_{k\notin I}y_k}+\nrm{\sum_{k\in I}y_k}$. For $0<k<J$ the subsum over
$\{0,k\}$ gives $\nrm{Ry_k+Ry_0}=\nrm{R(y_k+y_0)}=\nrm{Ry_k}+\nrm{Ry_0}$ with $\nrm{Ry_k}=\nrm{Ry_0}$, and
the parallelogram identity $\nrm{p-p'}^2=2\nrm p^2+2\nrm{p'}^2-\nrm{p+p'}^2$ gives $Ry_k=Ry_0$. As
$R0=0$, induction on $a$, using additivity of $R$ on the equality case formed by the prefix over
$\{0,\dots,a-1\}$ and $y_a$, gives
\[
R\Delta_i(g,a2^{-m})=a\,R\Delta_i(g,2^{-m})\qquad(a\in\N,\ a\le2^{m+l}).
\]
For $t=n/2^m>0$ with $n\in\N$, apply this with $l=n$ to $a=n$ and to $a=2^m$; this gives
$R\Delta_i(g,t)=t\,R\Delta_i(g,1)$.

It remains to show $R\Delta_i(g,1)=R\Delta_i(0,1)$. For $x\in\Gd$ and $l\in\N$, equivariance for
$\sigma=(0,-l)$ at the points $x\hA i{2^l}$ and $x$, positive homogeneity, $RT_\sigma=T'_\sigma R$
and the preceding identity give
\[
R\Delta_i(\dil{2^{-l}}x,1)=2^{-l}\,T'_\sigma\bigl(R\Delta_i(x,2^l)\bigr)=T'_\sigma\bigl(R\Delta_i(x,1)\bigr).
\]
Applied to $x=g$ and $x=0$, and since $T'_\sigma$ preserves distances, this shows that
$\nrm{R\Delta_i(\dil{2^{-l}}g,1)-R\Delta_i(0,1)}$ does not depend on $l$. On the other hand
\[
\nrm{\Delta_i(\dil{2^{-l}}g,1)-\Delta_i(0,1)}\le L\,d\bigl(\dil{2^{-l}}g\,\hA i1,\hA i1\bigr)
+L\,2^{-l}d(g,0)\to0,
\]
by the Lipschitz bound, \cref{lem:geometry}(a) and continuity of the product, because
$d(y,y')\le10\,\varrho(y^{-1}y')$. By continuity of $R$ the constant distance is zero.

(b) For $t>0$ this is (a). For $t=0$ both sides vanish. For $t<0$,
$\Delta_i(g,t)=-\Delta_i(g\hA it,-t)=-(-t)\Delta_i(0,1)$. Finally
$\hA01\hA1w\hA0{-1}\hA1{-w}=\Zc w$, so with $x_1=x\hA01$, $x_2=x_1\hA1w$, $x_3=x_2\hA0{-1}$,
\[
b(x\Zc w)-b(x)=\Delta_1(x_3,-w)+\Delta_0(x_2,-1)+\Delta_1(x_1,w)+\Delta_0(x,1)
=-w\Delta_1(0,1)-\Delta_0(0,1)+w\Delta_1(0,1)+\Delta_0(0,1)=0.
\]
\end{proof}

\begin{lemma}\label{lem:head}
Let $L_0\in\R$ with $L_0\ge1$.
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be a real normed space with $\emb XN{L_0}$ for every $N\in\N$, and let $K\subseteq\Gd$
be finite. There is $f\colon G\to X$ with $d(x,y)\le12L_0\nrm{f(x)-f(y)}$ and
$\nrm{f(x)-f(y)}\le d(x,y)$ for all $x,y\in K$.
\item Let $N_\bullet\colon\N\to\N$ and $D_\bullet\colon\N\to\R$ be arbitrary, $S=S(N_\bullet,D_\bullet)$,
and assume $\emb{\XS}N{L_0}$ for every $N\in\N$. For every $n\in\N$ and every finite $K\subseteq\Gd$
there are $r\in\N$ and $f\colon G\to\mathcal T_{n,r}$ such that for all $x,y\in K$,
$\nrm{f(x)-f(y)}\le d(x,y)$, and $d(x,y)\le24L_0\nrm{f(x)-f(y)}$ if $\pi x=\pi y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose $e\in\N$ with $\dil{2^e}(K)\subseteq\iota(\Gamma)$ (\cref{lem:geometry}(c)) and
$k\colon G\to\Gamma$ with $\iota k(x)=\dil{2^e}x$ on $K$, put $N=\max(\{0\}\cup\{\dW(1,k(x)):x\in K\})$,
so that $k(K)\subseteq B_N$, and let $\varphi$ and $c>0$ witness $\emb XN{L_0}$. Since
$2^ed(x,y)\le\dW(k(x),k(y))\le12\cdot2^ed(x,y)$ on $K$ by \cref{lem:geometry}(a),(b), the map
$f=(12L_0c2^e)^{-1}\varphi\circ k$ has both properties.

(b) Let $\varepsilon=1/(576L_0^2)$. Enumerate $\Gd=\{\xi_0,\xi_1,\dots\}$, put
$K'_m=\{0\}\cup K\cup\{\xi_l:l<m\}$ and $K''_m=\bigcup_{u\in\Fol m}uK'_m$, a finite subset of $\Gd$.
Let $F_m\colon G\to\XS$ be given by (a) on $K''_m$. By \cref{lem:upper}(a), for $y\in\XS$,
\[
\textstyle\sum_{k<n}\nrm{y_k}^2\le\nrm{\mathrm{head}_n(y)}^2,\qquad
\nrm{\mathrm{head}_n(y)}\le\Theta_n\nrm y,\quad
\Theta_n=\sum_{k<n}(1+(N_k+1)\Ez/D_k^2)^{1/2},
\]
where $\nrm{y_k}=\blk{y_k}{N_k}{D_k}$ on the left. Hence $f_m=\mathrm{head}_n\circ F_m$,
$K_m=K'_m$, $J_m=\{0,\dots,n-1\}$, $Z_{m,k}=\HK{N_k}$ and $L=\Theta_n$ are averaging data. Its
averaged map $b$ takes values in an ultraproduct of Hilbert spaces, and with $R=\id$ and
$T'_\sigma=T_\sigma$ from \cref{lem:average}(d) the hypotheses of \cref{lem:rigid} hold by
\cref{def:ultra} and \cref{lem:average}(b),(d). If $x,y\in K$ and $\pi x=\pi y$, then $y=x\Zc w$ with
$w\in\Zd$, so $b(x)=b(y)$ by \cref{lem:rigid}(b), that is, $\Ulim\nrm{a_m(y)-a_m(x)}=0$.

Let $\mathcal P$ be the finite set of pairs $(x,y)\in K^2$ with $\pi x=\pi y$ and $x\ne y$. The sum
over $\mathcal P$ of $\nrm{a_m(y)-a_m(x)}^2/d(x,y)^2$ tends to $0$ along $\Uf$, and for $m\ge1$ it is
the mean over $u=(x',e)\in\Fol m$ of
$\Sigma(u)=\sum_{\mathcal P}2^{-2e}\nrm{\mathrm{head}_n(F_m(uy)-F_m(ux))}^2/d(x,y)^2$. Hence there are
$m\ge1$ and $u=(x',e)\in\Fol m$ with $\Sigma(u)<\varepsilon$. For all $x,y\in K$ put
$\Delta_{xy}=F_m(ux)-F_m(uy)$ and $\alpha_{xy}=2^ed(x,y)=d(ux,uy)$; for pairs in $\mathcal P$ the
choice of $u$ gives $\nrm{\mathrm{head}_n(\Delta_{xy})}^2\le\varepsilon\,\alpha_{xy}^2$.
Since $\sum_k\nrm{(\Delta_{xy})_k}^2$ converges to $\nrm{\Delta_{xy}}^2$ and $\mathcal P$ is finite,
there is one $N_0\in\N$ with $\nrm{\Delta_{xy}}^2-\varepsilon\alpha_{xy}^2\le
\sum_{k<n+N_0}\nrm{(\Delta_{xy})_k}^2$ for every $(x,y)\in\mathcal P$.

Put $r=N_0$ and $f(x)=2^{-e}\,\mathrm{tail}_{n,r}(F_m(ux))$. As $ux,uy\in K''_m$ for $x,y\in K$,
(a) gives $\nrm{\mathrm{tail}_{n,r}(\Delta_{xy})}\le\nrm{\Delta_{xy}}\le\alpha_{xy}$, that is,
$\nrm{f(x)-f(y)}\le d(x,y)$. For $(x,y)\in\mathcal P$, (a) also gives
$\nrm{\Delta_{xy}}^2\ge\alpha_{xy}^2/(144L_0^2)=4\varepsilon\alpha_{xy}^2$, so by the first inequality
for $\mathrm{head}_n$
\[
\nrm{\mathrm{tail}_{n,r}(\Delta_{xy})}^2=\sum_{k<n+N_0}\nrm{(\Delta_{xy})_k}^2-\sum_{k<n}\nrm{(\Delta_{xy})_k}^2
\ge(4\varepsilon-\varepsilon)\alpha_{xy}^2-\varepsilon\alpha_{xy}^2\ge\varepsilon\alpha_{xy}^2,
\]
that is, $d(x,y)\le24L_0\nrm{f(x)-f(y)}$; for $x=y$ there is nothing to prove.
\end{proof}

\begin{proof}[Proof of \cref{prop:tail}(i)]
Enumerate $\Gd=\{\xi_0,\xi_1,\dots\}$, put $K_m=\{0\}\cup\{\xi_l:l<m\}$ and
$K''_m=\bigcup_{u\in\Fol m}uK_m$, a finite subset of $\Gd$ by \cref{lem:geometry}(c). Apply
\cref{lem:head}(b) with $n=m$ to $K''_m$, obtaining $r_m$ and $f_m\colon G\to\mathcal T_{m,r_m}$. Then
$0\in K_m$, and $\xi_l\in K_m$ for $m>l$. For $u\in\Fol m$ and $g,h\in K_m$ the points $ug,uh$ lie in
$K''_m$, so the upper bound holds; if $\pi g=\pi h$, then $\pi(ug)=\pi(uh)$, as
$\pi(x'\dil{2^e}g)=\pi x'+2^e\pi g$, so $d(ug,uh)\le24L_0\nrm{f_m(ug)-f_m(uh)}$. Thus
$(r_m,f_m,K_m)$ with $c_0=1/(24L_0)$ is a tail system.
\end{proof}

\section{Minimal lifts and horizontal paths}\label{sec:lifts}

This section, \cref{sec:linear} and \cref{sec:recover} prove \cref{prop:tail}(ii). Fix a tail system
with constant $c_0>0$ (\cref{def:tail}) and let $b$ be the averaged map (\cref{def:ultra}) of the
averaging data it forms with $J_m=\{0,\dots,r_m-1\}$,
$Z_{m,j}=(\HK{N_{m+j}},\blk{\cdot}{N_{m+j}}{D_{m+j}})$ and $L=1$; its levels have the indices
$\beta=(u,j)\in\Fol m\times J_m$, $\kappa_\beta=N_{m+j}$ and $\delta_\beta=D_{m+j}$.

\needspace{8\baselineskip}
\begin{definition}\label{def:lift}
Lists, their mass $\mass W$, the synthesis $\syn KDW$ and the operations on lists are as in
\cref{def:list}. Let $I,J$ be finite sets, $\kappa\colon J\to\N$ and $\delta\colon J\to\R$; for
$\beta=(u,j)\in I\times J$ write $\kappa_\beta=\kappa(j)$, $\delta_\beta=\delta(j)$. Let $\mathcal B$ be
the $\ell_2$-sum of the spaces $(\HK{\kappa_\beta},\blk\cdot{\kappa_\beta}{\delta_\beta})$ and
$\mathcal P$ the Hilbert $\ell_2$-sum of the spaces $\HK{\kappa_\beta}\times\R$, $\beta\in I\times J$. A
\emph{lift} is a family $L=(h_\beta,W_\beta)_{\beta}$ with $h_\beta\in\HK{\kappa_\beta}$ and lists
$W_\beta$. Its \emph{value}, \emph{pair}, \emph{Hilbert part} and \emph{mass vector} are
\[
\mathrm{val}(L)=\bigl(h_\beta+\syn{\kappa_\beta}{\delta_\beta}{W_\beta}\bigr)_\beta\in\mathcal B,\quad
\mathrm{pr}(L)=\bigl(h_\beta,\mass{W_\beta}\bigr)_\beta\in\mathcal P,\quad
\hpart L=(h_\beta)_\beta,\quad \mass L=(\mass{W_\beta})_\beta\in\R^{I\times J},
\]
with the Hilbert norm on $\hpart L$ and the Euclidean norm on $\R^{I\times J}$. Lifts are added and
multiplied by scalars coordinatewise, and a bijection $\varpi$ of $I$ acts by
$(L\varpi)_{(u,j)}=L_{(\varpi u,j)}$.

Now let the level $m\in\N$ be $(\Fol m,J_m,\kappa_m,\delta_m)$ with finite sets $J_m$, and let
$\mathcal B_\Uf$, $\mathcal P_\Uf$ be the ultraproducts along $\Uf$ of the spaces $\mathcal B$,
$\mathcal P$ of the levels (\cref{def:ultra}). A sequence $\mathbf L=(L_m)$ of lifts at the levels $m$
is \emph{bounded} if $\sup_m\nrm{\mathrm{pr}(L_m)}<\infty$; then $\mathrm{val}(\mathbf L)\in\mathcal B_\Uf$
and $\mathrm{pr}(\mathbf L)\in\mathcal P_\Uf$ denote the classes of $(\mathrm{val}(L_m))_m$ and
$(\mathrm{pr}(L_m))_m$ (bounded by \cref{lem:primal}(a)). For a similarity $\sigma$ let $T_\sigma$ and
$T'_\sigma$ be the maps that the row permutations fixed in \cref{def:ultra} induce on $\mathcal B_\Uf$
and on $\mathcal P_\Uf$.
\end{definition}

\begin{lemma}\label{lem:primal}
\begin{enumerate}[label=(\alph*)]
\item At one level $(I,J,\kappa,\delta)$: $\nrm{\mathrm{val}(L)}\le\nrm{\mathrm{pr}(L)}$ for every lift $L$; for
every $y\in\mathcal B$ and $\epsilon>0$ there is a lift $L$ with $\mathrm{val}(L)=y$ and
$\nrm{\mathrm{pr}(L)}^2\le\nrm y^2+\epsilon$; and for all lifts $L,L'$,
\[
\nrm{\mathrm{pr}(L)-\mathrm{pr}(L')}^2\le2\nrm{\mathrm{pr}(L)}^2+2\nrm{\mathrm{pr}(L')}^2-\nrm{\mathrm{val}(L)+\mathrm{val}(L')}^2.
\]
\item For every $y\in\mathcal B_\Uf$ there is a bounded sequence of lifts $\mathbf L^y=(L^y_m)$, the
\emph{minimal lifts} of $y$, with $\mathrm{val}(\mathbf L^y)=y$ and
$\nrm{\mathrm{pr}(L^y_m)}\to\nrm y$ along $\Uf$. The \emph{minimal pair} $\Rmin(y)=\mathrm{pr}(\mathbf L^y)$
satisfies $\nrm{\Rmin(y)}=\nrm y$, and for every bounded sequence of lifts $\mathbf L$,
\[
\nrm{\mathrm{pr}(\mathbf L)-\Rmin(\mathrm{val}(\mathbf L))}^2\le2\bigl(\nrm{\mathrm{pr}(\mathbf L)}^2-\nrm{\mathrm{val}(\mathbf L)}^2\bigr).
\]
\item If $\mathbf L$ is a bounded sequence of lifts with $\nrm{\mathrm{pr}(\mathbf L)}\le\nrm{\mathrm{val}(\mathbf L)}$, then
$\mathrm{pr}(\mathbf L)=\Rmin(\mathrm{val}(\mathbf L))$. For $y,y'\in\mathcal B_\Uf$, $c>0$ and every
similarity $\sigma$: $\Rmin(y+y')=\Rmin(y)+\Rmin(y')$ if $\nrm{y+y'}=\nrm y+\nrm{y'}$;
$\Rmin(cy)=c\Rmin(y)$; $\Rmin(T_\sigma y)=T'_\sigma\Rmin(y)$; and
\[
\nrm{\Rmin(y')-\Rmin(y)}\le\sqrt{2\bigl((\nrm y+\nrm{y'-y})^2-\nrm{y'}^2\bigr)}+\nrm{y'-y}.
\]
In particular $\Rmin$ is continuous.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Summing over $\beta$ the bound of \cref{lem:primalnorm} gives the first assertion, and choosing
for every $\beta$ a decomposition of $y_\beta$ whose cost in \cref{lem:primalnorm} exceeds
$\blk{y_\beta}{\kappa_\beta}{\delta_\beta}^2$ by at most $\epsilon/(\card{I\times J}+1)$ gives the
second. The last assertion is the parallelogram law for $\mathrm{pr}(L),\mathrm{pr}(L')$
together with
$\nrm{\mathrm{pr}(L)+\mathrm{pr}(L')}=\nrm{\mathrm{pr}(L+L')}\ge\nrm{\mathrm{val}(L+L')}=\nrm{\mathrm{val}(L)+\mathrm{val}(L')}$.

(b) Let $(y_m)$ be a representative of $y$ with $\nrm{y_m}\le B$, and let $L^y_m$ be given by (a) for $y_m$ and
$\epsilon=1/(m+1)$. Then $\nrm{\mathrm{pr}(L^y_m)}^2\le B^2+1$, $\mathrm{val}(\mathbf L^y)=y$ and
$\nrm{y_m}\le\nrm{\mathrm{pr}(L^y_m)}\le(\nrm{y_m}^2+1/(m+1))^{1/2}$; both bounds tend to $\nrm y$ along $\Uf$.
Hence $\nrm{\Rmin(y)}=\nrm y$, and the last inequality of (a) for $L_m$ and $L^y_m$, with
$y=\mathrm{val}(\mathbf L)$, gives in the limit
$\nrm{\mathrm{pr}(\mathbf L)-\Rmin(y)}^2\le2\nrm{\mathrm{pr}(\mathbf L)}^2+2\nrm y^2-\nrm{2y}^2$.

(c) Under the hypothesis of the first assertion the right side of (b) is at most $0$. The three identities follow
from it applied to the following bounded sequences: the sum of $\mathbf L^y$ and $\mathbf L^{y'}$, with value $y+y'$ and
pair $\Rmin(y)+\Rmin(y')$ of norm at most $\nrm y+\nrm{y'}=\nrm{y+y'}$; $(cL^y_m)$, with value $cy$ and pair
$c\Rmin(y)$; and $\mathbf L^y$ with rows permuted by the permutations of $\sigma$, with value $T_\sigma y$ and pair
$T'_\sigma\Rmin(y)$, both of norm $\nrm y$. Finally the sum of $\mathbf L^y$ and $\mathbf L^{y'-y}$ has value $y'$
and pair $\Rmin(y)+\Rmin(y'-y)$ of norm at most $\nrm y+\nrm{y'-y}$, so by (b) its distance from $\Rmin(y')$ is at
most the square root in the display; add $\nrm{\Rmin(y'-y)}=\nrm{y'-y}$. The bound tends to $0$ as $y'\to y$.
\end{proof}

By \cref{def:ultra}, \cref{lem:average}(b),(d) and \cref{lem:primal}(b),(c), the map $b$, $R=\Rmin$ and the
norm-preserving linear maps $T_\sigma,T'_\sigma$ satisfy the hypotheses of \cref{lem:rigid} with $L=1$.

From now on the levels are those of $b$, and
$\Delta_i(g,t)=b(g\hA it)-b(g)$ for $g\in G$, $i\in\{0,1\}$, $t\in\R$. Let $\mathbf L^{(i)}$ be the minimal lifts
of $\Delta_i(0,1)$, the \emph{reference lifts}, and put $H^i_m=\hpart{L^{(i)}_m}$, $\ell^i_m=\mass{L^{(i)}_m}$. The
\emph{segment lift} $\Sigma(g,i,t)$ is $\mathbf L^{\Delta_i(g,t)}$ if $t>0$, the sequence $((-1)L_m)$ for
$\mathbf L=\mathbf L^{\Delta_i(g',-t)}$, $g'=g\hA it$, if $t<0$, and the constant zero lift (all $h_\beta=0$, all
lists empty) if $t=0$. For a path $p=((i_0,t_0),\dots,(i_{n-1},t_{n-1}))$ and $g\in G$ put $g_0=g$,
$g_{k+1}=g_k\hA{i_k}{t_k}$, and let the \emph{path lift} $\Pi(g,p)$ be the levelwise sum of the segment lifts
$\Sigma(g_k,i_k,t_k)$, $k<n$. The \emph{signed Hilbert reference sum} and the \emph{unsigned mass
reference sum} of $p$ at level $m$ are
\[
\sum_kt_kH^{i_k}_m\qquad\text{and}\qquad\sum_k\abs{t_k}\,\ell^{i_k}_m .
\]
For an array $W=(W_\beta)$ of lists at one level and $t\in\R^{I\times J}$ put
\[
\Ynorm W=\Bigl(\sum_\beta\blk{\syn{\kappa_\beta}{\delta_\beta}{W_\beta}}{\kappa_\beta}{\delta_\beta}^2\Bigr)^{1/2},
\qquad \Et W=\sum_\beta t_\beta\,\mass{W_\beta},
\]
and write $W(L)=(W_\beta)_\beta$ for a lift $L=(h_\beta,W_\beta)_\beta$.

\begin{lemma}\label{lem:paths}
\begin{enumerate}[label=(\alph*)]
\item For all $g\in G$ and paths $p$, $\Pi(g,p)$ is bounded and $\mathrm{val}(\Pi(g,p))=b(g\pprod p)-b(g)$.
\item If $g\in\Gd$ and $t_k\in\Zd$ for all $k$, then along $\Uf$
\[
\Bigl\lVert\hpart{\Pi(g,p)_m}-\sum_kt_kH^{i_k}_m\Bigr\rVert\to0,
\]
\[
\Bigl\lVert\mass{\Pi(g,p)_m}-\sum_k\abs{t_k}\,\ell^{i_k}_m\Bigr\rVert\to0.
\]
\item For every $m$ and every path $p$ with $\pprod p=(u,v,w)$, the signed Hilbert reference sum is
\[
\sum_kt_kH^{i_k}_m=uH^0_m+vH^1_m,
\]
and the unsigned mass reference sum satisfies
\[
\Bigl(\sum_k\abs{t_k}\ell^{i_k}_m\Bigr)_\beta\le\plen p\,(\ell^0_m+\ell^1_m)_\beta\qquad\text{for every }\beta.
\]
\item Let $g,h\in G$ and let $p,q,r$ be paths with $\pprod p=h$, $\pprod q=g$ and $g\pprod r=h$. Then along $\Uf$
\[
\nrm{\mathrm{val}(\Pi(0,p)_m)-\mathrm{val}(\Pi(0,q)_m)-\mathrm{val}(\Pi(g,r)_m)}\to0,
\]
and if moreover $g\in\Gd$ and all steps of $p,q,r$ lie in $\Zd$, then
$\nrm{\hpart{\Pi(0,p)_m}-\hpart{\Pi(0,q)_m}-\hpart{\Pi(g,r)_m}}\to0$.
\item At one level $(I,J,\kappa,\delta)$, for all lifts $L,L_1,L_2,L_3$ and $t\in\R^{I\times J}$:
\[
\Ynorm{W(L_1)-W(L_2)-W(L_3)}\le\nrm{\mathrm{val}(L_1)-\mathrm{val}(L_2)-\mathrm{val}(L_3)}+\nrm{\hpart{L_1}-\hpart{L_2}-\hpart{L_3}},
\]
$\nrm{\mathrm{val}(L)}-\nrm{\hpart L}\le\Ynorm{W(L)}$, $\Et{W(L)}\le\nrm t\,\nrm{\mathrm{pr}(L)}$ and
$\nrm{\mass L}\le\nrm{\mathrm{pr}(L)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Minimal lifts are bounded by \cref{lem:primal}(b), multiplication by $-1$ keeps every $\mass{W_\beta}$ and
hence $\nrm{\mathrm{pr}}$, and the zero lift has pair $0$. The value of $\Sigma(g,i,t)$ is $\Delta_i(g,t)$; for $t<0$
because $g'\hA i{-t}=g$ gives $\Delta_i(g,t)=-\Delta_i(g',-t)$ and $\mathrm{val}((-1)L)=-\mathrm{val}(L)$. Values and
pairs are additive, so by induction on $p$ the path lift is bounded and its value telescopes to $b(g\pprod p)-b(g)$.

(b) Let $g'\in\Gd$ and $s\in\Zd$, $s>0$. By the remark after \cref{lem:primal}, \cref{lem:rigid} gives
$\Rmin(\Delta_i(g',s))=s\Rmin(\Delta_i(0,1))$, so $\nrm{\mathrm{pr}(L^{\Delta_i(g',s)}_m)-s\,\mathrm{pr}(L^{(i)}_m)}\to0$
along $\Uf$; as $\hpart\cdot$ and $\mass\cdot$ collect coordinates of the pair, this is (b) for one step with $t>0$.
For $t<0$ apply this to $L=L^{\Delta_i(g',s)}_m$ with $g'=g\hA it$, $s=-t=\abs t$, and note
$-\hpart L-tH^i_m=-(\hpart L-sH^i_m)$ and $\mass{(-1)L}=\mass L$; for $t=0$ both sides vanish.
For a path add the steps; the points $g_k$ lie in $\Gd$ by \cref{lem:geometry}(c).

(c) Induction on $p$: prepending the step $(i,t)$ replaces $\pprod p$ by $\hA it\pprod p$, whose first two
coordinates are those of $\pprod p$ with $t$ added in coordinate $i$; and
$\abs t\,(\ell^i_m)_\beta\le\abs t\,(\ell^0_m+\ell^1_m)_\beta$ since masses are nonnegative, while $\plen p$
increases by $\abs t$.

(d) By (a) the three values represent $b(h)-b(0)$, $b(g)-b(0)$ and $b(h)-b(g)$, whose combination is $0$. For the
Hilbert parts, (b) reduces the claim to the signed Hilbert reference sums, which by (c) are
$h_1H^0_m+h_2H^1_m$, $g_1H^0_m+g_2H^1_m$ and $(h_1-g_1)H^0_m+(h_2-g_2)H^1_m$ for $g=(g_1,g_2,g_3)$,
$h=(h_1,h_2,h_3)$, and cancel.

(e) Synthesis is additive under concatenation and $\syn KD{(cW)}=c\,\syn KDW$, so the array of syntheses of
$W(L_1)-W(L_2)-W(L_3)$, whose norm in $\mathcal B$ is the left side, is
$\mathrm{val}(L_1)-\mathrm{val}(L_2)-\mathrm{val}(L_3)$ minus the image in $\mathcal B$ of
$\hpart{L_1}-\hpart{L_2}-\hpart{L_3}$, and this image is not longer than its preimage as $\blk\cdot KD\le\nrm\cdot$
(\cref{lem:upper}). The second bound is proved in the same way, the third is the Cauchy--Schwarz inequality
followed by the fourth, and the fourth holds because $\mass L$ collects coordinates of $\mathrm{pr}(L)$.
\end{proof}

For the commutator path $p=((0,1),(1,1),(0,-1),(1,-1))$ we have $\pprod p=\Zc1$, and at every level $m$
its signed Hilbert reference sum is $0$, as (c) gives, and its unsigned mass reference sum is
$2\ell^0_m+2\ell^1_m$.

For $g,h\in\Gd$, with the paths $p_{gh}$, the arrays $W_g,V_{gh}$, $U_{gh}=W_h-W_g-V_{gh}$ and the
errors $e_{gh}$ of the proof of \cref{prop:tail}(ii), and with $t=\ell^0_m+\ell^1_m$, we have
$\nrm t\le T=1+\sum_i\nrm{\Delta_i(0,1)}$ for $\Uf$-almost all $m$ by (e) and \cref{lem:primal}(b); $\nrm{e_{gh}}\to0$ by (b);
$\Ynorm{U_{gh}}\to0$ by (d) and (e); and if $g\ne h$ and $\pi g=\pi h$, the signed Hilbert reference sum of
$p_{gh}$ vanishes by (c), so (a), (b), (e) and \cref{lem:average}(c) give $\Ynorm{V_{gh}}\ge\tfrac78c_0\,d(g,h)$
for $\Uf$-almost all $m$.

\section{Uniform linearisation on the derivative columns}\label{sec:linear}

This section proves \cref{prop:linear}, stated in \cref{sec:blocks}, with the conventions given
there. We use the objects of \cref{def:bump,def:blocknorm}; recall $\Gram=\chol^t\chol$,
$\chol_{10}=0$ and $\chol_{00},\chol_{11}>0$ (\cref{lem:translates}(e)).

Fix $K\in\N$. Let $\widetilde H_K$ be the Hilbert sum of copies of $\LL$ indexed by the pairs
$(e,j)$ with $e\le K$ and $j\in\{0,1\}$, and for $x\in G$ and $i\in\{0,1\}$ let $W_i(x)\in\widetilde H_K$
have the coordinates $W_i(x)_{ej}=\chol_{ji}\,\Tr{2^e}x\bump$. Put
\[
k_K(x,y)=\sum_{e\le K}\ip{\Tr{2^e}x\bump}{\Tr{2^e}y\bump},\qquad
\varkappa_{il}=\nrm{\Uv i\bump}_2\,\en{\Uv l\bump}+\abs{\Gram_{il}}\,\nrm{\bump}_2\,\en{\bump},\qquad
\kB=\sum_{i,l<2}\varkappa_{il}.
\]

\begin{lemma}\label{lem:kernel}
\begin{enumerate}[label=(\alph*)]
\item For all $x,y\in G$ and $i,l\in\{0,1\}$,
$\abs{\ip{\VK ix}{\VK ly}-k_K(x,y)\,\Gram_{il}}\le\frac25\varkappa_{il}$ and
$\ip{W_i(x)}{W_l(y)}=\Gram_{il}\,k_K(x,y)$; hence
$\abs{\ip{\VK ix}{\VK ly}-\ip{W_i(x)}{W_l(y)}}\le\kB$.
\item Let $\mathcal I$ be a set, $H$ a real inner product space, $H'$ a real Hilbert space,
$v\colon\mathcal I\to H$, $v'\colon\mathcal I\to H'$ and $c\ge0$ with
$\abs{\ip{v_p}{v_q}-\ip{v'_p}{v'_q}}\le c$ for all $p,q\in\mathcal I$. For every $a\in H$ there is
$a'\in H'$ with $\nrm{a'}\le\nrm a$ and $\abs{\ip a{v_p}-\ip{a'}{v'_p}}\le\sqrt c\,\nrm a$ for every
$p\in\mathcal I$.
\item For every $a\in\HK K$ there is $a'\in\widetilde H_K$ with $\nrm{a'}\le\nrm a$ and
$\abs{\ip a{\VK ix}-\ip{a'}{W_i(x)}}\le\sqrt{\kB}\,\nrm a$ for all $x\in G$ and $i\in\{0,1\}$;
and for every $b\in\widetilde H_K$ there is $b'\in\HK K$ with $\nrm{b'}\le\nrm b$ and
$\abs{\ip b{W_i(x)}-\ip{b'}{\VK ix}}\le\sqrt{\kB}\,\nrm b$ for all $x\in G$ and $i\in\{0,1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\delta=d(x,y)$. For $r>0$ and $f,g\in\{\bump,\Uv0\bump,\Uv1\bump\}$,
\cref{lem:translates} and its change of variables show that $\Tr rxf$ vanishes at every $z$ with $d(x,z)>r/10$, that
$\ip{\Tr rxf}{\Tr rxg}=\int fg$, and that $\nrm{\Tr ryg-\Tr rxg}_2\le\en g\,\delta/r$. Hence, by
Cauchy--Schwarz,
\[
\Bigl\lvert\ip{\Tr rxf}{\Tr ryg}-\int fg\Bigr\rvert=\abs{\ip{\Tr rxf}{\Tr ryg-\Tr rxg}}\le\nrm f_2\,\en g\,\frac\delta r .
\]
The difference $\ip{\VK ix}{\VK ly}-k_K(x,y)\Gram_{il}$ is the sum over $e\le K$ of
$\Delta_e=\ip{\Tr{2^e}x\Uv i\bump}{\Tr{2^e}y\Uv l\bump}-\Gram_{il}\ip{\Tr{2^e}x\bump}{\Tr{2^e}y\bump}$.
If $\delta>2^e/5$, then for every $z$ either $d(x,z)>2^e/10$ or $d(y,z)\ge\delta-d(x,z)>2^e/10$, so
both pairings in $\Delta_e$ vanish and $\Delta_e=0$. If $\delta\le2^e/5$, write
$\Delta_e=(\ip{\Tr{2^e}x\Uv i\bump}{\Tr{2^e}y\Uv l\bump}-\Gram_{il})-\Gram_{il}(\ip{\Tr{2^e}x\bump}{\Tr{2^e}y\bump}-1)$
and use the last display twice, with $\int\bump^2=1$, to get $\abs{\Delta_e}\le\varkappa_{il}\,\delta/2^e$.
Thus $\abs{\Delta_e}\le\varkappa_{il}\,t_e$ with $t_e=\delta/2^e$ if $\delta/2^e\le1/5$ and $t_e=0$
otherwise. With $h_e=2\min(\delta/2^e,1/5)$ one checks $t_e\le h_e-h_{e+1}$ in both cases, so
$\sum_{e\le K}t_e\le h_0\le2/5$. The identity for $W$ is
$\ip{W_i(x)}{W_l(y)}=\sum_{e\le K}\sum_j\chol_{ji}\chol_{jl}\ip{\Tr{2^e}x\bump}{\Tr{2^e}y\bump}$
together with $\sum_j\chol_{ji}\chol_{jl}=\Gram_{il}$; the last assertion follows as
$\frac25\varkappa_{il}\le\varkappa_{il}\le\kB$.

(b) Let $V$ be the space of finitely supported $t\colon\mathcal I\to\R$ with
$\lone t=\sum_p\abs{t_p}$, and put $St=\sum_pt_pv_p$, $S't=\sum_pt_pv'_p$. Expanding both squares,
\[
\nrm{St}^2-\nrm{S't}^2=\sum_{p,q}t_pt_q\bigl(\ip{v_p}{v_q}-\ip{v'_p}{v'_q}\bigr)\le c\,\lone t^2,
\]
so $\nrm{St}\le\nrm{S't}+\sqrt c\,\lone t$. On $H'\times V$ the function
$\nu(y,t)=\nrm a(\nrm y+\sqrt c\,\lone t)$ is sublinear. On the graph $\{(S't,t):t\in V\}$, whose
points determine $t$, the linear functional $(S't,t)\mapsto\ip a{St}$ is bounded by
$\nrm a\nrm{St}\le\nu(S't,t)$. By the Hahn--Banach theorem it extends to a linear
$g\colon H'\times V\to\R$ with $g\le\nu$. Applied to $(\pm y,0)$ this gives
$\abs{g(y,0)}\le\nrm a\nrm y$, so by the Riesz representation theorem there is $a'\in H'$ with
$\ip{a'}y=g(y,0)$ for all $y$ and $\nrm{a'}\le\nrm a$. For the unit mass $\mathbf 1_p$ at $p$,
$\ip a{v_p}=g(v'_p,\mathbf 1_p)=\ip{a'}{v'_p}+g(0,\mathbf 1_p)$, and
$\abs{g(0,\mathbf 1_p)}\le\nu(0,\pm\mathbf 1_p)=\sqrt c\,\nrm a$.

(c) is (b) for $\mathcal I=G\times\{0,1\}$, $c=\kB$ and the families $(x,i)\mapsto\VK ix$ and
$(x,i)\mapsto W_i(x)$, in both orders, using (a) and the completeness of $\HK K$ and $\widetilde H_K$.
\end{proof}

The second ingredient is a telescoping expansion along the scales. Let $n\in\N$ and let
$F\colon\R^n\to\R$ be of class $C^2$; write $\partial_kF(v)=F'(v)\mathbf e_k$ for the unit vectors
$\mathbf e_k$. Let $D>0$, $K\in\N$ and $c_{ek}\in\LL$ for $e\in\N$ and $k<n$, and put
$s_e=\sum_{k<n}\nrm{c_{ek}}_2$. For $x\in G$ let
\[
u_e(x)=\bigl(D^{-1}\ip{\Tr{2^e}x\bump}{c_{ek}}\bigr)_{k<n}\in\R^n,\qquad
y_e(x)=\sum_{l=e}^Ku_l(x),
\]
so that $y_e=0$ for $e>K$, and let $b_e=\sum_{k<n}b_{ek}$, where $b_{ek}\in\LL$ is the class of
$z\mapsto\partial_kF(y_{e+1}(z))\,c_{ek}(z)$ if this function is square integrable and $b_{ek}=0$ otherwise. Under the hypothesis of (b) and (c) every such function is square integrable (proof of (b)).

\begin{lemma}\label{lem:taylor}
Let $\gamma_1,\gamma_2\in\R$.
\begin{enumerate}[label=(\alph*)]
\item If $\nrm{F'(v)}\le\gamma_1$ for all $v$, then $\abs{F(y)-F(u)}\le\gamma_1\nrm{y-u}_\infty$ for
all $y,u\in\R^n$. If $\nrm{F''(v)}\le\gamma_2$ for all $v$, then
$\abs{F(y+u)-F(y)-F'(y)u}\le\gamma_2\nrm u_\infty^2$ for all $y,u\in\R^n$.
\item If $\nrm{F'(v)}\le\gamma_1$ for all $v$, then $\nrm{b_e}_2\le\gamma_1s_e$ for every $e\in\N$.
\item If $F(0)=0$, $\nrm{F'(v)}\le\gamma_1$ and $\nrm{F''(v)}\le\gamma_2$ for all $v$, then for every
$x\in G$
\[
\Bigl\lvert F(y_0(x))-\sum_{e\le K}D^{-1}\ip{\Tr{2^e}x\bump}{b_e}\Bigr\rvert
\le\gamma_2\bigl(1+\en\bump\bigr)D^{-2}\sum_{e\le K}s_e^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the mean value inequality. Under the respective derivative bounds, as $\nrm{\mathbf e_k}_\infty=1$,
$\abs{\partial_kF(v)}\le\gamma_1$ and $\abs{\partial_kF(v)-\partial_kF(w)}\le\gamma_2\nrm{v-w}_\infty$.

(b) By \cref{lem:translates}, $\nrm{\Tr{2^e}x\bump}_2=1$, and by its Lipschitz bound and Cauchy--Schwarz
$\abs{u_e(y)_k-u_e(x)_k}\le D^{-1}\en\bump\,\nrm{c_{ek}}_2\,d(x,y)/2^e$. As
$d(x,z)\le10\,\varrho(x^{-1}z)\to0$ for $z\to x$ (\cref{lem:geometry}(a)), each $u_e$, hence each $y_e$,
is continuous. So $z\mapsto\partial_kF(y_{e+1}(z))$ is continuous and bounded by $\gamma_1$, and
its product with $c_{ek}$ is square integrable, and $b_{ek}$ has norm at most $\gamma_1\nrm{c_{ek}}_2$. Summing over $k$
gives (b).

(c) Since $y_{K+1}=0$, $F(0)=0$ and $y_e=y_{e+1}+u_e$ for $e\le K$, the left-hand side is at most
$\sum_{e\le K}(\abs{\alpha_e}+\abs{\beta_e})$, where, at the point $x$,
\[
\alpha_e=F(y_{e+1}+u_e)-F(y_{e+1})-F'(y_{e+1})u_e,\qquad
\beta_e=F'(y_{e+1})u_e-D^{-1}\ip{\Tr{2^e}x\bump}{b_e}.
\]
By Cauchy--Schwarz $\nrm{u_e(x)}_\infty\le D^{-1}s_e$, so $\abs{\alpha_e}\le\gamma_2D^{-2}s_e^2$ by (a).
Since $F'(v)u=\sum_ku_k\,\partial_kF(v)$,
\[
\beta_e=D^{-1}\sum_{k<n}\int\Tr{2^e}x\bump(z)\,\bigl(\partial_kF(y_{e+1}(x))-\partial_kF(y_{e+1}(z))\bigr)\,c_{ek}(z)\,dz .
\]
If $\Tr{2^e}x\bump(z)\ne0$ then $d(x,z)\le2^e/10$ by \cref{lem:translates}, and by the estimate in (b)
\[
\nrm{y_{e+1}(x)-y_{e+1}(z)}_\infty\le\sum_{l=e+1}^KD^{-1}\en\bump\,s_l\,\frac{2^e/10}{2^l}=D^{-1}\tau_e,
\qquad \tau_e=\frac{\en\bump}{10}\sum_{l=e+1}^K2^{e-l}s_l .
\]
Bounding the middle factor by $\gamma_2D^{-1}\tau_e$ by (a) and applying Cauchy--Schwarz to
$\abs{\Tr{2^e}x\bump}\,\abs{c_{ek}}$ gives $\abs{\beta_e}\le\gamma_2D^{-2}\tau_es_e$. Finally, by
$s_es_l\le(s_e^2+s_l^2)/2$, $\sum_{l>e}2^{e-l}\le1$ and $\sum_{e<l}2^{e-l}\le1$,
\[
\sum_{e\le K}\tau_es_e=\frac{\en\bump}{10}\sum_{e\le K}\sum_{l=e+1}^K2^{e-l}s_es_l\le\frac{\en\bump}{10}\sum_{e\le K}s_e^2\le\en\bump\sum_{e\le K}s_e^2,
\]
and the two sums together give the bound, with no factor depending on $K$.
\end{proof}

\begin{proof}[Proof of \cref{prop:linear}]
Since $\gamma_1\ge\nrm{F'(0)}\ge0$ and $\gamma_2\ge0$, the numbers
\begin{gather*}
A=\sum_{h,i<2}\abs{\chol_{hi}},\quad S=2n^2A^2M^2,\quad
Q=\chol_{00}^{-1}+\chol_{11}^{-1}\bigl(1+\abs{\chol_{01}}\chol_{00}^{-1}\bigr),\\
H=\sqrt{2Q^2\gamma_1^2S},\quad
C=H+\sqrt{\kB}\,H+\gamma_2\bigl(1+\en\bump\bigr)S+\gamma_1\sqrt{\kB}\,M
\end{gather*}
are nonnegative. Let $K\in\N$, $D\ge1$, $a_k$, $d_k$ and $j$ be as in the statement; for $n=0$ take
$b=0$. For $a\in\widetilde H_K$, $i\in\{0,1\}$ and $e\le K$ put $m_i(a)_e=\sum_{h<2}\chol_{hi}a_{eh}\in\LL$,
so that $\ip a{W_i(x)}=\sum_{e\le K}\ip{\Tr{2^e}x\bump}{m_i(a)_e}$ and, as
$\nrm{m_i(a)_e}_2\le A\sum_h\nrm{a_{eh}}_2$, $\sum_{e\le K}\nrm{m_i(a)_e}_2^2\le2A^2\nrm a^2$.

By \cref{lem:kernel}(c) choose $a_k^0\in\widetilde H_K$ with $\nrm{a_k^0}\le M$ and
$\abs{\ip{a_k}{\VK ix}-\ip{a_k^0}{W_i(x)}}\le\sqrt{\kB}\,M$ for all $x,i$, and apply the notation of
\cref{lem:taylor} to $c_{ek}=m_{d_k}(a^0_k)_e$ for $e\le K$ and $c_{ek}=0$ for $e>K$. Then
$y_0(x)=(D^{-1}\ip{a_k^0}{W_{d_k}(x)})_{k<n}$, and $s_e^2\le n\sum_k\nrm{c_{ek}}_2^2$ gives
$\sum_{e\le K}s_e^2\le S$. Solve $\chol^tv_e=\mathbf e_jb_e$ in each scale: $v\in\widetilde H_K$ has
the coordinates $v_{e0}=\chol_{00}^{-1}[j=0]\,b_e$ and
$v_{e1}=\chol_{11}^{-1}([j=1]\,b_e-\chol_{01}\chol_{00}^{-1}[j=0]\,b_e)$, where $[\cdot]$ is $1$ or $0$.
As $\chol_{10}=0$, $m_i(v)_e=[i=j]\,b_e$, so $\ip v{W_j(x)}=\sum_{e\le K}\ip{\Tr{2^e}x\bump}{b_e}$ and
$\ip v{W_{j'}(x)}=0$ for $j'\ne j$; and $\nrm{v_{ei}}_2\le Q\nrm{b_e}_2$ with \cref{lem:taylor}(b)
gives $\nrm v\le H$. By \cref{lem:kernel}(c) choose $b\in\HK K$ with $\nrm b\le H\le C$ and
$\abs{\ip v{W_i(x)}-\ip b{\VK ix}}\le\sqrt{\kB}\,H$ for all $x,i$.

Fix $x\in G$. Splitting at $\ip v{W_j(x)}/D$ and at $F(y_0(x))$, and using \cref{lem:taylor}(c) with
$D^{-2}\le D^{-1}$, and \cref{lem:taylor}(a) for arguments that differ by at most $\sqrt{\kB}\,M/D$ in
every coordinate,
\[
\Bigl\lvert \frac{\ip b{\VK jx}}D-F\Bigl(\Bigl(\frac{\ip{a_k}{\VK{d_k}x}}D\Bigr)_k\Bigr)\Bigr\rvert
\le\frac{\sqrt{\kB}\,H}D+\frac{\gamma_2(1+\en\bump)S}D+\frac{\gamma_1\sqrt{\kB}\,M}D\le\frac CD .
\]
For $j'\ne j$, $\abs{\ip b{\VK{j'}x}}=\abs{\ip b{\VK{j'}x}-\ip v{W_{j'}(x)}}\le\sqrt{\kB}\,H\le C$, and
dividing by $D$ gives the second estimate.
\end{proof}

\section{Recovering central distances in \texorpdfstring{$\ell_1$}{l1}}\label{sec:recover}


After the second averaging (\cref{lem:average}, as applied in \cref{sec:lifts}), a dyadic point $g$ carries at each level an array
of lists $W_g$, and a central pair $(g,h)$ is seen in the block norms of the lists $V_{gh}$ along a
path from $g$ to $h$ (\cref{lem:paths}). To pass to $\ell_1$ we test the lists with finitely many
vectors, partition the range of the tested values by a smooth grid of mesh $\mesh$, and record for
each cell the weights of the points whose tested values lie in it; \cref{prop:linear} replaces
each bump of the grid by a pairing with a block vector up to an error $C/D$. The resulting $\ell_1$
norm is bounded by $A(\nrm t_2\,\Ynorm W+\Et W/D_*)$, where $D_*$ is a lower bound for the
parameters of the blocks, and the second term is controlled by choosing the level after fixing the
finite set and the grid. \Cref{lem:deletion} produces the tests, \cref{lem:partition} gives the
estimates, \cref{lem:level} treats one level, and the section ends with the proof of
\cref{prop:tail}(ii).

\begin{definition}\label{def:grid}
An \emph{array} consists of a finite set $I$, maps $\kappa\colon I\to\N$ and $\delta\colon I\to\R$,
and a list $W_\beta$ as in \cref{def:list} for each $\beta\in I$; we write
$S_\beta W=\syn{\kappa_\beta}{\delta_\beta}{W_\beta}\in\HK{\kappa_\beta}$; $W-W'$ is as in
\cref{def:list}, and $\Ynorm W$ and $\Et W$ are as before \cref{lem:paths}. For $t\colon I\to\R$ put
$\nrm t_2=(\sum_{\beta\in I}t_\beta^2)^{1/2}$.
Let $\varsigma(s)=\phi(s)/(\phi(s)+\phi(1-s))$, where $\phi(s)=e^{-1/s}$ for $s>0$ and $\phi(s)=0$
otherwise; $\varsigma$ is smooth and nondecreasing, vanishes on $(-\infty,0]$ and equals $1$ on
$[1,\infty)$. Let $n,N\in\N$ and $\mesh\in\R$. For $l\in\{0,\dots,2N+3\}^n$ put $p_k=l_k-N-2$ and
\[
\gw l(v)=\prod_{k<n}\bigl(\varsigma(v_k/\mesh-p_k)-\varsigma(v_k/\mesh-p_k-1)\bigr)\quad(v\in\R^n),\qquad
z_{l,k}=\mesh(p_k+1),
\]
and let $P$ be the set of these $l$ with $\gw l(0)=0$. A \emph{test family} of size $n$ consists of
$a_{k\beta}\in\HK{\kappa_\beta}$ and $d_k\in\{0,1\}$ for $k<n$ and $\beta\in I$; it defines
$\varphi_\beta(x)\in\R^n$ by $\varphi_\beta(x)_k=\ip{a_{k\beta}}{\VK{d_k}x}/\delta_\beta$ for $x\in G$.
Given a test family and $t\colon I\to\R$, put for $\beta\in I$, $l\in P$ and $j\in\{0,1\}$
\[
\Lam(W)_{\beta lj}=t_\beta\sum_{(x,w)\in W_\beta}\gw l(\varphi_\beta(x))\,w_j,\qquad
\lam(W)=\sum_{\beta\in I}\sum_{l\in P}\sum_{j<2}\abs{\Lam(W)_{\beta lj}},
\]
where the sum runs over the entries of the list $W_\beta$.
\end{definition}

\begin{lemma}\label{lem:deletion}
Let $W$ be an array on $I,\kappa,\delta$, let $t,e\colon I\to\R$ with $t_\beta\ge0$ for all $\beta$,
and let $C,M,\epsilon\in\R$ with $C\ge0$, $M>0$, $\epsilon>0$ and
$\mass{W_\beta}\le Ct_\beta+\abs{e_\beta}$ for all $\beta\in I$. Then there are
$a_\beta\in\HK{\kappa_\beta}$ $(\beta\in I)$ with $\nrm{a_\beta}\le M$ and
$\abs{\ip{a_\beta}{\VK jx}/\delta_\beta}\le M$ for all $\beta\in I$, $x\in G$, $j\in\{0,1\}$, and
\[
\Ynorm W-\epsilon-C/M-\Bigl(\sum_{\beta\in I}e_\beta^2\Bigr)^{1/2}
\le\sum_{\beta\in I}t_\beta\ip{a_\beta}{S_\beta W}.
\]
\end{lemma}

\begin{proof}
Put $b_\beta=\blk{S_\beta W}{\kappa_\beta}{\delta_\beta}$ and $Y=\Ynorm W$. By the definition of
the block norm as a supremum over admissible vectors (\cref{def:blocknorm}) there are admissible
$a'_\beta$ for $\kappa_\beta,\delta_\beta$ with $\ip{a'_\beta}{S_\beta W}>b_\beta-\epsilon/(\card I+1)$.
Put $s_\beta=b_\beta/Y$ if $Y\ne0$ and $s_\beta=0$ otherwise. Then $s_\beta\ge0$,
$\sum_\beta s_\beta^2\le1$, $s_\beta\le1$, and since $\sum_\beta s_\beta b_\beta=Y$ when $Y\ne0$,
\[
Y-\epsilon\le\sum_\beta s_\beta\ip{a'_\beta}{S_\beta W}.
\]
An admissible vector $a$ for $K,D$ has $\nrm a\le1$ and $\abs{\ip a{\VK jx}/D}\le1$, because the
defining inequality bounds $\nrm a^2+\sum_i(\ip a{\VK ix}/D)^2$ by $1$; expanding the synthesis,
$\ip a{\syn KD{W'}}=\sum_{(x,w)\in W'}\sum_{i<2}(\ip a{\VK ix}/D)\,w_i$, so by Cauchy--Schwarz in
$\R^2$, $\abs{\ip a{\syn KD{W'}}}\le\mass{W'}$ for every list $W'$. Call $\beta$ \emph{retained} if
$t_\beta>0$ and $s_\beta\le Mt_\beta$, and put $a_\beta=(s_\beta/t_\beta)a'_\beta$ for retained
$\beta$ and $a_\beta=0$ otherwise. As $s_\beta/t_\beta\le M$ on retained $\beta$, both bounds by $M$
hold, and $t_\beta\ip{a_\beta}{S_\beta W}=s_\beta\ip{a'_\beta}{S_\beta W}$ there. For $\beta$ not
retained $t_\beta\le s_\beta/M$, hence
$s_\beta\ip{a'_\beta}{S_\beta W}\le s_\beta\mass{W_\beta}\le(C/M)s_\beta^2+s_\beta\abs{e_\beta}$. Summing,
using $\sum_\beta s_\beta^2\le1$ and
$\sum_\beta s_\beta\abs{e_\beta}\le(\sum_\beta e_\beta^2)^{1/2}$, gives
$\sum_\beta s_\beta\ip{a'_\beta}{S_\beta W}\le\sum_\beta t_\beta\ip{a_\beta}{S_\beta W}+C/M
+(\sum_\beta e_\beta^2)^{1/2}$, and the assertion follows.
\end{proof}

\begin{lemma}\label{lem:partition}
Let $n,N\in\N$ and $\mesh,M\in\R$.
\begin{enumerate}[label=(\alph*)]
\item If $\mesh>0$, $M\le\mesh N$ and $v\in\R^n$ satisfies $\abs{v_k}\le M$ for all $k<n$, then
$\abs{v_k-\sum_{l\in P}\gw l(v)\,z_{l,k}}\le\mesh$ for every $k<n$.
\item For every array $W$, every test family of size $n$ and every $t$ with $t_\beta\ge0$ for all
$\beta$, $\lam(W)\le2\Et W$.
\item Let $W$ be an array, let $t_\beta\ge0$ for all $\beta$, and take a test family of size $n$
with $\abs{\varphi_\beta(x)_k}\le M$ for all $\beta,x,k$. Suppose $\mesh>0$ and $M\le\mesh N$, and let
$b_\beta\in\HK{\kappa_\beta}$ $(\beta\in I)$ and $k_0,k_1<n$ satisfy $a_{k_j\beta}=b_\beta$ for all
$\beta$ and $d_{k_j}=j$ for $j\in\{0,1\}$. Then
$\sum_{\beta}t_\beta\ip{b_\beta}{S_\beta W}\le\mesh(N+2)\lam(W)+2\mesh\,\Et W$.
\item If $\mesh>0$ and $M\ge0$, there is $A\ge0$ such that for every finite set $I$, all
$\kappa\colon I\to\N$, $\delta\colon I\to\R$ and $D_*\ge1$ with $D_*\le\delta_\beta$ for all $\beta$,
every test family of size $n$ with $\nrm{a_{k\beta}}\le M$ for all $k,\beta$, every $t$ with
$t_\beta\ge0$ for all $\beta$, and every array $W$ on $I,\kappa,\delta$,
\[
\lam(W)\le A\bigl(\nrm t_2\,\Ynorm W+\Et W/D_*\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For $p\in\Z$ let $g_p(s)=\varsigma(s/\mesh-p)-\varsigma(s/\mesh-p-1)$, so that
$\gw l(v)=\prod_kg_{p_k}(v_k)$. Since $\varsigma$ is nondecreasing with values in $[0,1]$, $0\le g_p\le1$;
$g_p(s)=0$ if $s/\mesh\le p$ or $s/\mesh\ge p+2$. Hence for $\mesh>0$, $g_p(s)\ne0$ implies
$\abs{s-\mesh(p+1)}\le\mesh$, and $g_p(0)\ne0$ implies $p<0<p+2$, that is $p=-1$. Telescoping,
$\sum_{m=0}^{2N+3}g_{m-N-2}(s)=\varsigma(s/\mesh+N+2)-\varsigma(s/\mesh-N-2)$, and expanding the product,
\[
\sum_{l}\gw l(v)=\prod_{k<n}\bigl(\varsigma(v_k/\mesh+N+2)-\varsigma(v_k/\mesh-N-2)\bigr)\in[0,1],
\]
the sum running over all $l\in\{0,\dots,2N+3\}^n$; it equals $1$ if $\mesh>0$ and $\abs{v_k}\le\mesh N$ for
all $k$. If $\gw l(0)\ne0$, every factor $g_{p_k}(0)$ is nonzero, so $p_k=-1$ and $z_{l,k}=0$ for all
$k$. Finally $0\le l_k\le2N+3$ gives $\abs{z_{l,k}}\le\abs\mesh(N+2)$ for every $\mesh$; in (a), (c)
and (d) we have $\mesh>0$.

(a) The indices outside $P$ have $z_{l,k}=0$, so the sum over $P$ equals the sum over all $l$, and
$\sum_l\gw l(v)=1$. Thus $v_k-\sum_l\gw l(v)z_{l,k}=\sum_l\gw l(v)(v_k-z_{l,k})$, and each term with
$\gw l(v)\ne0$ has $g_{p_k}(v_k)\ne0$, hence $\abs{v_k-z_{l,k}}\le\mesh$. The sum is at most
$\mesh\sum_l\gw l(v)=\mesh$.

(b) For an entry $(x,w)$ of $W_\beta$ and $\rho_l=\gw l(\varphi_\beta(x))$ we have
$\abs{t_\beta\rho_lw_j}\le t_\beta\rho_l\nrm w_2$ and $\sum_{l\in P}\rho_l\le1$, so the entry
contributes at most $2t_\beta\nrm w_2$ to $\sum_{l\in P}\sum_j\abs{\Lam(W)_{\beta lj}}$ by the
triangle inequality. Summing over the entries and over $\beta$ gives $\lam(W)\le2\Et W$.

(c) Fix $\beta$ and an entry $(x,w)$ of $W_\beta$. By hypothesis
$\ip{b_\beta}{\VK jx}/\delta_\beta=\varphi_\beta(x)_{k_j}$, which by (a) differs from
$\sum_{l\in P}\gw l(\varphi_\beta(x))z_{l,k_j}$ by at most $\mesh$. Expanding the synthesis as in the
proof of \cref{lem:deletion} and using $\abs{w_j}\le\nrm w_2$,
\[
t_\beta\ip{b_\beta}{S_\beta W}\le\sum_{l\in P}\sum_{j<2}z_{l,k_j}\Lam(W)_{\beta lj}
+2\mesh\,t_\beta\mass{W_\beta}.
\]
Bounding $z_{l,k_j}\Lam(W)_{\beta lj}\le\mesh(N+2)\abs{\Lam(W)_{\beta lj}}$ and summing over $\beta$
gives (c).

(d) Each $\gw l$ is a product of smooth functions of one coordinate, hence smooth, and vanishes
outside the box $\prod_k[\mesh p_k,\mesh(p_k+2)]$; so its first and second derivatives are bounded on
$\R^n$ with the sup norm. \Cref{prop:linear} applied to $\gw l-\gw l(0)$, which vanishes at $0$,
and to the bound $M$ gives $C_l\ge0$ such that for all $K\in\N$, $D\ge1$, $a_k\in\HK K$ with
$\nrm{a_k}\le M$, $d_k\in\{0,1\}$ $(k<n)$ and $j\in\{0,1\}$ there is $b\in\HK K$ with $\nrm b\le C_l$,
\[
\bigl|\ip b{\VK jx}/D-\gw l\bigl((\ip{a_k}{\VK{d_k}x}/D)_{k<n}\bigr)+\gw l(0)\bigr|\le C_l/D,\qquad
\abs{\ip b{\VK{j'}x}/D}\le C_l/D\ (j'\ne j)
\]
for all $x\in G$. Put $A=\sum_{l\in P}2\bigl(2(1+C_l)+2C_l\bigr)$. Fix the data, $l\in P$ and $j$,
and for each $\beta$ let $b_\beta$ be the vector given for $K=\kappa_\beta$, $D=\delta_\beta\ge1$ and
$a_k=a_{k\beta}$. As $\gw l(0)=0$, $\abs{\ip{b_\beta}{\VK jx}/\delta_\beta-\gw l(\varphi_\beta(x))}
\le C_l/\delta_\beta$. Since $0\le\gw l\le1$ and $C_l/\delta_\beta\le C_l$, both scaled pairings of
$b_\beta$ are bounded by $1+C_l$ in absolute value, so $(2(1+C_l))^{-1}b_\beta$ is admissible, as
$C_l^2+2(1+C_l)^2\le4(1+C_l)^2$. Applying this to $\pm b_\beta$ gives
$\abs{\ip{b_\beta}u}\le2(1+C_l)\blk u{\kappa_\beta}{\delta_\beta}$ for all $u\in\HK{\kappa_\beta}$.
Expanding the synthesis and using the two column estimates with $\abs{w_i}\le\nrm w_2$,
\[
\Bigl|\sum_{(x,w)\in W_\beta}\gw l(\varphi_\beta(x))w_j-\ip{b_\beta}{S_\beta W}\Bigr|
\le\frac{2C_l}{\delta_\beta}\mass{W_\beta}.
\]
Hence, as $\delta_\beta\ge D_*$,
$\abs{\Lam(W)_{\beta lj}}\le2(1+C_l)\,t_\beta\blk{S_\beta W}{\kappa_\beta}{\delta_\beta}
+(2C_l/D_*)\,t_\beta\mass{W_\beta}$. Summing over $\beta$ with
$\sum_\beta t_\beta\blk{S_\beta W}{\kappa_\beta}{\delta_\beta}\le\nrm t_2\Ynorm W$ (Cauchy--Schwarz),
then over $j<2$ and $l\in P$, gives
$\lam(W)\le\sum_{l\in P}2\bigl(2(1+C_l)\nrm t_2\Ynorm W+2C_l\Et W/D_*\bigr)\le
A\bigl(\nrm t_2\Ynorm W+\Et W/D_*\bigr)$.
\end{proof}

At one level, the tests for all ordered pairs of a finite set are put into one test family, and
the map is $g\mapsto\Lam(W_g)$.

\begin{lemma}\label{lem:level}
Let $c_0>0$ and $T\ge1$. There are $C,c,\theta\in\R$ with $C\ge0$, $c>0$ and $\theta>0$ such that
for every finite $K\subseteq G$ there is $A\ge0$ with the following property. Let $I$ be a finite
set, $\kappa\colon I\to\N$, $\delta\colon I\to\R$, $D_*\ge1$ with $D_*\le\delta_\beta$ for all
$\beta$, and $t\colon I\to\R$ with $t_\beta\ge0$ for all $\beta$ and $\nrm t_2\le T$. For
$g,h\in G$ let $W_g$ and $V_{gh}$ be arrays on $I,\kappa,\delta$ and $e_{gh}\colon I\to\R$, and put
$U_{gh}=(W_h-W_g)-V_{gh}$. Suppose that for all $g,h\in K$
\begin{enumerate}[label=(\roman*)]
\item $\mass{V_{gh,\beta}}\le14\,d(g,h)\,t_\beta+\abs{e_{gh,\beta}}$ for all $\beta\in I$;
\item if $g\ne h$, then $(\sum_\beta e_{gh,\beta}^2)^{1/2}\le\theta\,d(g,h)$;
\item if $g\ne h$, then $A\bigl(T\,\Ynorm{U_{gh}}+\Et{U_{gh}}/D_*\bigr)\le\theta\,d(g,h)$;
\item if $g\ne h$ and $\pi g=\pi h$, then $\frac78c_0\,d(g,h)\le\Ynorm{V_{gh}}$.
\end{enumerate}
Then central $\ell_1$ maps with constants $C,c$ exist on $K$ (\cref{def:central}).
\end{lemma}

\begin{proof}
Put
\begin{gather*}
M=\frac{56}{c_0},\quad\mesh=\frac{c_0}{128T^2(1+c_0)},\quad N=\ceil{M/\mesh},\quad Q=\mesh(N+2),\\
\theta=\min\Bigl(\frac{c_0}{16},\frac{c_0}{8Q}\Bigr),\quad C=28T^2+\frac{Tc_0}8+\theta,\quad
c=\frac{c_0}{8Q}.
\end{gather*}
Then $M\le\mesh N$, $Q\theta\le c_0/8$, and $2\mesh(14T^2+Tc_0/16)\le c_0/4$, since $T\le T^2$ gives
$14T^2+Tc_0/16\le14T^2(1+c_0)$ and $2\mesh\cdot14T^2(1+c_0)=28c_0/128$. Given $K$, let $A$ be the
constant of \cref{lem:partition}(d) for $2\card K^2$, $\mesh$, $N$, $M$.

For an ordered pair $(g,h)$ of distinct points of $K$ with $\pi g=\pi h$, put $d=d(g,h)>0$ and
apply \cref{lem:deletion} to $V_{gh}$, $e_{gh}$, the constant $14d$ (by (i)), $M$ and
$\epsilon=c_0d/16$. Since $14d/M=c_0d/4$, $(\sum_\beta e_{gh,\beta}^2)^{1/2}\le\theta d\le c_0d/16$
and $\Ynorm{V_{gh}}\ge\frac78c_0d$, the resulting $b^{gh}$ satisfies
$\sum_\beta t_\beta\ip{b^{gh}_\beta}{S_\beta V_{gh}}\ge(\frac78-\frac1{16}-\frac14-\frac1{16})c_0d
=c_0d/2$, with $\nrm{b^{gh}_\beta}\le M$ and scaled pairings bounded by $M$; for all other ordered
pairs of $K$ put $b^{gh}=0$. Enumerate $K\times K\times\{0,1\}$ by $\{i\in\N:i<2\card K^2\}$ and let
the test with index $((g,h),j)$ be $b^{gh}$ with direction $j$. For this test family, $\mesh$, $N$
and $t$, let $\Phi(g)=\Lam(W_g)$, its coordinates indexed by $I\times P\times\{0,1\}$ enumerated by
an initial segment of $\N$.

Concatenation adds, and negation of the weights changes the sign of, $S_\beta$ and $\Lam$; hence
$\Lam(W-W')=\Lam(W)-\Lam(W')$, $\lone{\Phi(x)-\Phi(y)}=\lam(W_y-W_x)$,
$\lam(W)\le\lam(W')+\lam(W-W')$, $\lam(W-W')=\lam(W'-W)$ and $\lam(W-W)=0$. Let $x,y\in K$. If
$x=y$ both sides of the two inequalities vanish. Otherwise put $d=d(x,y)>0$ and $R=W_y-W_x$, so that
$U_{xy}=R-V_{xy}$. By \cref{lem:partition}(d), $\nrm t_2\le T$ and (iii), $\lam(U_{xy})\le\theta d$.
By (i), Cauchy--Schwarz and (ii),
$\Et{V_{xy}}\le14d\sum_\beta t_\beta^2+\sum_\beta t_\beta\abs{e_{xy,\beta}}\le14dT^2+T\theta d
\le(14T^2+Tc_0/16)d$. By \cref{lem:partition}(b),
\[
\lam(R)\le\lam(V_{xy})+\lam(U_{xy})\le2\Et{V_{xy}}+\theta d\le(28T^2+2T\theta+\theta)d\le Cd.
\]
If $\pi x=\pi y$, \cref{lem:partition}(c), applied with $b=b^{xy}$ and the indices $((x,y),0)$ and
$((x,y),1)$, gives
$c_0d/2\le Q\lam(V_{xy})+2\mesh\,\Et{V_{xy}}\le Q\lam(V_{xy})+c_0d/4$, and
$\lam(V_{xy})\le\lam(R)+\lam(V_{xy}-R)=\lam(R)+\lam(U_{xy})\le\lam(R)+\theta d$. Hence
$c_0d/4\le Q\lam(R)+Q\theta d\le Q\lam(R)+c_0d/8$, that is $\lam(R)\ge cd$.
\end{proof}

\begin{proof}[Proof of \cref{prop:tail}(ii)]
Let a tail system with constant $c_0>0$ be given, with $D_k\to+\infty$, and put
$T=1+\sum_{i<2}\nrm{\Delta_i(0,1)}\ge1$ as after the proof of \cref{lem:paths}. Let $C,c,\theta$ be
given by \cref{lem:level} for $c_0$ and $T$; they do not depend on the finite set. Let
$K\subseteq\Gd$ be finite and let $A$ be given by \cref{lem:level}. For $g,h\in\Gd$ fix a path
$p_{gh}$ from $g$ to $h$ with dyadic steps and $\plen{p_{gh}}\le14\,d(g,h)$
(\cref{lem:geometry}(c)), and let $p_{gh}$ be the empty path when either argument is outside $\Gd$.
All endpoint and length conditions used below concern dyadic arguments. At the level $m$ take the
index set $\Fol m\times\{0,\dots,r_m-1\}$ with $\kappa_\beta=N_{m+j}$ and $\delta_\beta=D_{m+j}$
for $\beta=(u,j)$, the mass vector $t=\ell^0_m+\ell^1_m$ (so $t_\beta\ge0$), the arrays
$W_g=W(\Pi(0,p_{0g})_m)$ and $V_{gh}=W(\Pi(g,p_{gh})_m)$, and
$e_{gh}=\mass{\Pi(g,p_{gh})_m}-\sum_k\abs{s_k}\,\ell^{i_k}_m$, where $p_{gh}=((i_k,s_k))_k$.

By \cref{lem:paths}(a) there is $B_{gh}\ge0$ with $\nrm{\mathrm{pr}(\Pi(g,p_{gh})_m)}\le B_{gh}$
for all $m$. We choose
\[
D_*=1+\sum_{(g,h)\in K\times K,\ g\ne h}\frac{2AT(B_{0h}+B_{0g}+B_{gh})+1}{\theta\,d(g,h)};
\]
then $D_*\ge1$, and $D_*$ does not depend on $m$.

By \cref{lem:paths}(b) and the consequences drawn after its proof, and since $K$ is finite, the
following hold for all $m$ in a set of $\Uf$: $\nrm t_2\le T$; for distinct $g,h\in K$,
$(\sum_\beta e_{gh,\beta}^2)^{1/2}\le\theta\,d(g,h)$ and $AT\,\Ynorm{U_{gh}}\le\theta\,d(g,h)/2$;
and for distinct $g,h\in K$ with $\pi g=\pi h$, $\Ynorm{V_{gh}}\ge\frac78c_0\,d(g,h)$. Since
$D_k\to+\infty$, there is $k_0$ with $D_k\ge D_*$ for $k\ge k_0$, so $\delta_\beta\ge D_*$ for all
$\beta$ at every level $m\ge k_0$, and these levels form a set of the free ultrafilter
$\Uf$. Fix one level $m$ in the intersection of these finitely many sets.

At this level (i) of \cref{lem:level} holds, since by \cref{lem:paths}(c)
$\mass{V_{gh,\beta}}=\bigl(\sum_k\abs{s_k}\ell^{i_k}_m\bigr)_\beta+e_{gh,\beta}
\le\plen{p_{gh}}\,t_\beta+\abs{e_{gh,\beta}}\le14\,d(g,h)\,t_\beta+\abs{e_{gh,\beta}}$. Moreover
$\Et{W-W'}=\Et W+\Et{W'}$, and $\Et{W(L)}\le\nrm t_2\nrm{\mathrm{pr}(L)}$ by \cref{lem:paths}(e);
hence
$\Et{U_{gh}}\le T(B_{0h}+B_{0g}+B_{gh})$. For distinct $g,h\in K$ the term of $(g,h)$ in $D_*$ gives
$\theta\,d(g,h)D_*\ge2AT(B_{0h}+B_{0g}+B_{gh})$, so $A\,\Et{U_{gh}}/D_*\le\theta\,d(g,h)/2$, and
together with $AT\,\Ynorm{U_{gh}}\le\theta\,d(g,h)/2$ this is (iii). Conditions (ii) and (iv) hold
by the choice of $m$. \Cref{lem:level} shows that central $\ell_1$ maps with constants $C,c$ exist
on $K$.
\end{proof}

\section{From central pairs to slow divergence}\label{sec:finish}

This section completes the proofs of \cref{thm:blocks,thm:main,cor:log} by comparing the central
$\ell_1$ maps of \cref{prop:tail} with the finite obstruction of \cref{lem:dual}.

\begin{lemma}\label{lem:completion}
For a finite $K\subseteq G$ let its \emph{central completion} be
$\compl K=K\cup\{g\,\Zc{w}:g,h\in K,\ g^{-1}h=(u,v,w)\}$.
\begin{enumerate}[label=(\alph*)]
\item If $K\subseteq\Gd$ is finite, then $\compl K\subseteq\Gd$.
\item Let $C,c\in\R$ with $C\ge0$, $c>0$, and let $K\subseteq G$ be finite. If central $\ell_1$
maps with constants $C,c$ exist on $\compl K$, then $\ell_1$ maps with constants $2C+c,c$ exist on
$K$.
\item Let $X$ be a normed additive commutative group. Suppose that for every $L_0\ge1$ such that
$\emb XN{L_0}$ holds for all $N\in\N$ there are $C,c\in\R$ with $C\ge0$, $c>0$ such that central
$\ell_1$ maps with constants $C,c$ exist on every finite $K\subseteq\Gd$. Then for every $D\in\R$,
$\emb XND$ fails for all sufficiently large $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $g,h\in\Gd$ we have $g^{-1}h\in\Gd$ by \cref{lem:geometry}(c), so its third coordinate
$w$ lies in $\Zd$, $\Zc w\in\Gd$ and $g\,\Zc w\in\Gd$.

(b) Let $\Phi\colon G\to\R^n$ be the central map on $\compl K$ and put
$\Psi(u,v,w)=((C+c)u,(C+c)v,\Phi(u,v,w))\in\R^{2+n}$. Fix $g,h\in K$, write
$g^{-1}h=(k_1,k_2,k_3)$, so that $k_1,k_2$ are the differences of the first two coordinates of $h$
and $g$, and put $m=g\,\Zc{k_3}\in\compl K$, $s=\abs{k_1}+\abs{k_2}$ and
$\ell=\lone{\Phi(g)-\Phi(h)}$. Then $\lone{\Psi(g)-\Psi(h)}=(C+c)s+\ell$. The first two coordinates
of a path product are the sums of the steps in the two directions, so $s\le d(g,h)$. Since
$\Zc{k_3}$ is central, $m^{-1}h=\Zc{-k_3}g^{-1}h=(k_1,k_2,0)=\hA1{k_2}\hA0{k_1}$, so $d(m,h)\le s$,
and $\pi m=\pi g$. The upper bound is $(C+c)s+\ell\le(C+c)\,d(g,h)+C\,d(g,h)$. For the lower bound,
the triangle inequality, the central estimate for the pair $g,m$ and the upper estimate for $m,h$
give
\[
c\,d(g,h)\le c\,d(g,m)+c\,d(m,h)\le\lone{\Phi(g)-\Phi(m)}+cs\le\ell+C\,d(m,h)+cs\le\ell+(C+c)s.
\]

(c) If the assertion fails for some $D$, then $\emb XMD$ holds for arbitrarily large $M$, so
$\emb XN{L_0}$ for every $N$ with $L_0=\max(D,1)$ by \cref{lem:geometry}(d). Let $C,c$ be given by
the hypothesis. For every finite $K\subseteq\Gd$ the set $\compl K$ is finite and dyadic by (a), so
$\ell_1$ maps with constants $2C+c,c$ exist on $K$ by (b). This contradicts \cref{lem:dual}; by its
proof, the obstructing set is a box $\ibox{N'}$, and these maps would give maps of distortion at
most $12(2C+c)/c$ on $B_{N'}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:blocks}]
Take $C_1=12L$, which is positive since $L=\sqrt{2(1+\Ez)}$, and $S=S(N_\bullet,D_\bullet)$
(\cref{def:blockseq}) for arbitrary $N_\bullet$ and for $D_\bullet$ with $D_k\ge1$ and
$D_k\to+\infty$. The upper bounds are \cref{lem:upper}(d). Let $L_0\ge1$ with $\emb{\XS}N{L_0}$ for
all $N$. \Cref{prop:tail}(i) gives a tail system for $N_\bullet,D_\bullet$ with constant
$1/(24L_0)$, and \cref{prop:tail}(ii), as $D_k\to+\infty$, gives $C\ge0$ and $c>0$ such that central
$\ell_1$ maps with constants $C,c$ exist on every finite $K\subseteq\Gd$. This is the hypothesis of
\cref{lem:completion}(c) for $X=\XS$, which gives the exclusion.
\end{proof}

\begin{lemma}\label{lem:reflexive}
For every block family $S=(E_k)_{k\in\N}$, the space $\XS=\ltwo{E_k}$ is complete, separable and
reflexive.
\end{lemma}

\begin{proof}
Completeness and separability hold for an $\ell_2$-sum of countably many finite-dimensional spaces,
and reflexivity follows from the standard identification of its dual with the $\ell_2$-sum of the duals.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Let $C_1$ be given by \cref{thm:blocks} and let $\omega\to+\infty$. For each $k$ choose $M_k\in\N$
with $\omega(N)\ge C_1(k+2)$ for all $N\ge M_k$, and put $N_0=M_0$,
$N_{k+1}=\max(N_k+1,M_{k+1})$. Then $N_\bullet$ is strictly increasing and $M_k\le N_k$, so
\[
N_k<N\quad\Longrightarrow\quad C_1(k+2)\le\omega(N).
\]
Apply \cref{thm:blocks} with $D_k=k+1$ and let $S$ be the resulting block family; $\XS$ is
separable and reflexive by \cref{lem:reflexive}, and the exclusion is that of \cref{thm:blocks}.
Let $N\ge N_0+1$. Since $N_j\ge j$, there is a least $j$ with $N\le N_j$; $j\ne0$ because $N>N_0$,
so $j=i+1$ with $N_i<N$. Hence $\emb{\XS}N{C_1(i+2)}$, as $D_{i+1}=i+2$, and
$C_1(i+2)\le\omega(N)$, so $\emb{\XS}N{\omega(N)}$ by \cref{lem:geometry}(d).
\end{proof}

\begin{proof}[Proof of \cref{cor:log}]
The function $N\mapsto\log\log(N+16)$ tends to $+\infty$; let $S$ be given by \cref{thm:main} for
it. $\XS$ is separable and reflexive by \cref{lem:reflexive}. If some $f\colon\Gamma\to\XS$
satisfied $\embf f\Gamma D$, then $\embf f{B_N}D$ for every $N$, against the failure of
$\emb{\XS}ND$ for some $N$. Now fix $\theta>0$ and $\kappa>0$ and put $\theta'=\theta/2$. Since
$\log y=o(y^{\theta'})$ as $y\to+\infty$ and $\log(N+16)\to+\infty$, we may choose $N_\theta\ge16$
such that $\log\log(N+16)\le2^{-\theta'}(\log(N+16))^{\theta'}$ for all $N\ge N_\theta$. For
$N\ge N_\theta$, use $N+16\le N^2$ to obtain $0\le\log(N+16)\le2\log N$ and
\[
\log\log(N+16)\le2^{-\theta'}(2\log N)^{\theta'}=(\log N)^{\theta/2}.
\]
Together with $\emb{\XS}N{\log\log(N+16)}$ for all sufficiently large $N$ and
\cref{lem:geometry}(d) this gives $\emb{\XS}N{y_N}$ with $y_N=(\log N)^{\theta/2}$ for all
sufficiently large $N$. As $y_N\to+\infty$, for all sufficiently large $N$ also $y_N>1/\kappa$,
hence $y_N<\kappa y_N^2=\kappa(\log N)^\theta$, and $D=y_N$ is as required.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, commit 5025cacb},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@article{NY18,
  author = {Naor, Assaf and Young, Robert},
  title = {Vertical perimeter versus horizontal perimeter},
  journaltitle = {Annals of Mathematics},
  series = {2},
  volume = {188},
  number = {1},
  year = {2018},
  pages = {171--279},
  doi = {10.4007/annals.2018.188.1.4},
  eprinttype = {arxiv},
  eprint = {1701.00620v2}
}

@article{Ost12,
  author = {Ostrovskii, Mikhail I.},
  title = {Embeddability of locally finite metric spaces into {Banach} spaces is finitely determined},
  journaltitle = {Proceedings of the American Mathematical Society},
  volume = {140},
  number = {8},
  year = {2012},
  pages = {2721--2730},
  doi = {10.1090/S0002-9939-2011-11272-3},
  eprinttype = {arxiv},
  eprint = {1103.0748v1}
}

@article{ANT13,
  author = {Austin, Tim and Naor, Assaf and Tessera, Romain},
  title = {Sharp quantitative nonembeddability of the {Heisenberg} group into superreflexive {Banach} spaces},
  journaltitle = {Groups, Geometry, and Dynamics},
  volume = {7},
  number = {3},
  year = {2013},
  pages = {497--522},
  doi = {10.4171/GGD/193},
  eprinttype = {arxiv},
  eprint = {1007.4238v1}
}

@article{NP11,
  author = {Naor, Assaf and Peres, Yuval},
  title = {{$L_p$} compression, traveling salesmen, and stable walks},
  journaltitle = {Duke Mathematical Journal},
  volume = {157},
  number = {1},
  year = {2011},
  pages = {53--108},
  doi = {10.1215/00127094-2011-002},
  eprinttype = {arxiv},
  eprint = {0904.4728v1}
}

@article{LN14,
  author = {Lafforgue, Vincent and Naor, Assaf},
  title = {Vertical versus horizontal {Poincar\'e} inequalities on the {Heisenberg} group},
  journaltitle = {Israel Journal of Mathematics},
  volume = {203},
  number = {1},
  year = {2014},
  pages = {309--339},
  doi = {10.1007/s11856-014-1088-x},
  eprinttype = {arxiv},
  eprint = {1212.2107v1}
}

@article{CK10,
  author = {Cheeger, Jeff and Kleiner, Bruce},
  title = {Differentiating maps into {$L^1$}, and the geometry of {BV} functions},
  journaltitle = {Annals of Mathematics},
  series = {2},
  volume = {171},
  number = {2},
  year = {2010},
  pages = {1347--1385},
  doi = {10.4007/annals.2010.171.1347}
}

@article{CKN11,
  author = {Cheeger, Jeff and Kleiner, Bruce and Naor, Assaf},
  title = {Compression bounds for {Lipschitz} maps from the {Heisenberg} group to {$L_1$}},
  journaltitle = {Acta Mathematica},
  volume = {207},
  number = {2},
  year = {2011},
  pages = {291--373},
  doi = {10.1007/s11511-012-0071-9},
  eprinttype = {arxiv},
  eprint = {0910.2026v1}
}

@article{NY22,
  author = {Naor, Assaf and Young, Robert},
  title = {Foliated corona decompositions},
  journaltitle = {Acta Mathematica},
  volume = {229},
  number = {1},
  year = {2022},
  pages = {55--200},
  doi = {10.4310/ACTA.2022.v229.n1.a2},
  eprinttype = {arxiv},
  eprint = {2004.12522v2}
}

@unpublished{LiuCarnot,
  author = {Liu, Zhouding},
  title = {{Carnot} groups do not embed into noncommutative {$L^1$}},
  date = {2026-12-28},
  pagetotal = {5},
  note = {PDF on GitHub at revision \href{https://raw.githubusercontent.com/ffxrqyzby954-create/Carnot-Groups-and-Noncommutative-L1/46546fdae46f36e3672d7ac652946101452df798/Noncommutative_L1.pdf}{\texttt{46546fd}}}
}

@unpublished{LiuVertical,
  author = {Liu, Zhouding},
  title = {Quantitative vertical inequalities for noncommutative {$L^1$}},
  date = {2026-12-28},
  pagetotal = {7},
  note = {PDF on GitHub at revision \href{https://raw.githubusercontent.com/ffxrqyzby954-create/Quantitative-Trace-Class-Distortion/881534dac450d7d70ac029a8a3f2256ea92a1215/Quantitative_Trace_Class.pdf}{\texttt{881534d}}}
}

@unpublished{Liu29,
  author = {Liu, Zhouding},
  title = {{Heisenberg} balls in the {Schatten} classes},
  date = {2026-12-29},
  pagetotal = {50},
  note = {PDF on GitHub at revision \href{https://raw.githubusercontent.com/ffxrqyzby954-create/Heisenberg-Balls-Schatten-Classes/590d89ac36b32944e10aed5f141bc51eba51a87a/Trace_Class.pdf}{\texttt{590d89a}}}
}

@report{Liu31,
  author = {Liu, Zhouding},
  title = {{Schatten} distortion of two-step groups and {Heisenberg} quotients},
  institution = {Zenodo},
  version = {1},
  date = {2026-12-31},
  pagetotal = {73},
  doi = {10.5281/zenodo.25843815}
}

@online{ZY27,
  author = {Zhang, Yutong and Yang, Yaoran},
  title = {The {Heisenberg} group and {Banach} spaces of cotype 2},
  date = {2027-01-01},
  organization = {Hexagon},
  version = {1},
  note = {2701.00457v1},
  url = {https://hexagonmath.org/2701.00457v1}
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:main,cor:log,thm:blocks,prop:linear,lem:completion,lem:reflexive} they are declarations of batch
\texttt{B0207} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake
project \texttt{papers/P0078/lean} of \cite{li2026math}; for all other numbered statements they are
declarations of batch \texttt{B0207}. A path such as
\texttt{B0207/Statements/Main.lean} denotes the file \path{batches/B0207/B0207/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0207}, and the names in it are relative to the namespace \texttt{B0207}; the names of the
file \texttt{B0207/Statements/Main.lean} are relative to the namespace \texttt{B0207.Statements}.
The files under \texttt{B0207/Base} belong to the same batch. A path such as
\texttt{P0078/Theorems.lean} denotes the file \path{papers/P0078/lean/P0078/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0078}. The Lake
project \texttt{papers/P0078/lean} requires Mathlib and batch \texttt{B0207} only. The declaration
\path{R0565} is the statement of \cref{thm:main} alone.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:main}] \path{ArbitrarilySlowHeisenbergDistortion}, \path{arbitrarilySlowHeisenbergDistortion}, \path{R0565}, \path{thm_main}, in \path{B0207/Statements/Main.lean}, \path{B0207/Main/Theorems.lean}, \path{B0207/Verify.lean}, \path{P0078/Theorems.lean}
\item[\cref{cor:log}] \path{cor_strict}, \path{eventually_rpow_half_lt}, \path{thm_noLogPower}, \path{NoLogPowerLowerBound}, \path{noLogPowerLowerBound}, \path{lp_two_separableSpace}, \path{lp_two_inclusionInDoubleDual_surjective}, in \path{P0078/Corollaries.lean}, \path{P0078/Theorems.lean}, \path{B0207/Main/Props.lean}, \path{B0207/Main/Theorems.lean}, \path{B0207/Main/Reflexive.lean}
\item[\cref{thm:blocks}] \path{cor_anyRadii}, \path{cor_anyRadii_family}, \path{lowerConstant}, \path{lowerConstant_pos}, \path{ballEmbedsWith_blockSequence}, \path{eventually_not_ballEmbedsWith_blockSequence}, in \path{P0078/Corollaries.lean}, \path{B0207/Block/TwoSided.lean}, \path{B0207/Main/Theorems.lean}
\item[\cref{lem:geometry}] \path{heisenbergDist_nonneg}, \path{heisenbergDist_self}, \path{heisenbergDist_comm}, \path{heisenbergDist_triangle}, \path{heisenbergDist_eq_zero}, \path{heisenbergDist_mul_left}, \path{heisenbergDist_dilation}, \path{heisenbergDist_horizontalStep}, \path{homogeneousNorm_le_heisenbergDist}, \path{heisenbergDist_le_homogeneousNorm}, \path{ofDiscrete_mul}, \path{ofDiscrete_one}, \path{ofDiscrete_inv}, \path{ofDiscrete_injective}, \path{wordDist_set_nonempty}, \path{heisenbergDist_le_wordDist}, \path{wordDist_le_heisenbergDist}, \path{one_le_heisenbergDist_ofDiscrete}, \path{discreteBox}, \path{ofDiscrete_mem_discreteBox}, \path{dyadicPoints_countable}, \path{dense_dyadicPoints}, \path{heisenbergMul_mem_dyadicPoints}, \path{heisenbergInv_mem_dyadicPoints}, \path{dilation_mem_dyadicPoints}, \path{exists_dilation_subset_range_ofDiscrete}, \path{exists_dyadic_path}, \path{ballEmbedsWith_of_le}, \path{ballEmbedsWith_mono}, in \path{B0207/Metric/PathMetric.lean}, \path{B0207/Group/Basic.lean}, \path{B0207/Metric/WordComparison.lean}, \path{B0207/Recovery/LOneEmbedding.lean}, \path{B0207/Metric/Dyadic.lean}, \path{B0207/Metric/DyadicPath.lean}, \path{B0207/Divergence/Rescale.lean}, \path{B0207/Main/Reduction.lean}
\item[\cref{lem:dual}] \path{Statements.HeisenbergBallsDualDistortion}, \path{heisenbergBallsDualDistortion}, \path{lOneToDual}, \path{norm_lOneToDual}, \path{lOneToDual_sub}, \path{heisenbergBalls_lOne_distortion_unbounded}, \path{discreteBox_dyadic}, \path{not_forall_lOneMaps}, in \path{B0207/Base/Main/Propositions.lean}, \path{B0207/Base/Main/HeisenbergNonembedding.lean}, \path{B0207/Recovery/L1Transfer.lean}, \path{B0207/Recovery/LOneEmbedding.lean}
\item[\cref{def:bump}] \path{IsTestFunction}, \path{mollifierProfile}, \path{mollifierNormalizer}, \path{mollifier}, \path{scaledTranslate}, \path{horizontalVector}, \path{horizontalDerivative}, \path{horizontalEnergy}, \path{LTwo}, \path{toLTwo}, \path{mollifierEnergy}, \path{gramMatrix}, \path{choleskyFactor}, in \path{B0207/Kernel/Mollifier.lean}, \path{B0207/Kernel/Translation.lean}, \path{B0207/Kernel/Horizontal.lean}, \path{B0207/Kernel/Lipschitz.lean}, \path{B0207/Block/Space.lean}, \path{B0207/Block/KernelComparison.lean}, \path{B0207/Kernel/Gram.lean}
\item[\cref{lem:translates}] \path{isTestFunction_mollifier}, \path{integral_mollifier_sq}, \path{IsTestFunction.horizontalDerivative}, \path{IsTestFunction.eq_zero_of_homogeneousNorm}, \path{integral_scaledTranslate_mul}, \path{scaledTranslate_eq_zero}, \path{memLp_scaledTranslate}, \path{hasDerivAt_toLTwo_scaledTranslate}, \path{norm_toLTwo_scaledTranslate_sub_le}, \path{gramMatrix_quadratic_pos}, \path{choleskyFactor_zero_zero_pos}, \path{choleskyFactor_one_one_pos}, \path{sum_choleskyFactor_mul}, in \path{B0207/Kernel/Mollifier.lean}, \path{B0207/Kernel/Translation.lean}, \path{B0207/Block/Space.lean}, \path{B0207/Kernel/Lipschitz.lean}, \path{B0207/Kernel/Gram.lean}
\item[\cref{def:blocknorm}] \path{BlockHilbert}, \path{blockPoint}, \path{blockVector}, \path{IsNormingFunctional}, \path{blockNorm}, \path{lowerConstant}, in \path{B0207/Block/Space.lean}, \path{B0207/Block/TwoSided.lean}
\item[\cref{def:blockseq}] \path{BlockSpace}, \path{norm_blockSpace}, \path{toBlockSpace}, \path{blockSubspace}, \path{blockSequence}, \path{discreteBox}, in \path{B0207/Block/Space.lean}, \path{B0207/Block/TwoSided.lean}, \path{B0207/Recovery/LOneEmbedding.lean}
\item[\cref{def:list}] \path{WeightedPoints}, \path{blockSynthesis}, \path{listLOneNorm}, \path{smulPoints}, \path{diffPoints}, in \path{B0207/Block/Primal.lean}, \path{B0207/Recovery/SingleLevel.lean}
\item[\cref{lem:primalnorm}] \path{pairingVector}, \path{isNormingFunctional_iff}, \path{inner_smul_blockSynthesis}, \path{decompositionCost}, \path{primalNorm}, \path{primalNorm_le_blockNorm}, \path{blockNorm_eq_primalNorm}, in \path{B0207/Block/Primal.lean}
\item[\cref{lem:upper}] \path{blockNormGroupNorm}, \path{blockNorm_smul}, \path{blockNorm_le_norm}, \path{blockNormConstant}, \path{norm_le_blockNorm}, \path{blockNorm_blockPoint_sub_le}, \path{blockNorm_blockPoint_sub_ge}, \path{ballEmbedsWith_blockSequence}, in \path{B0207/Block/Space.lean}, \path{B0207/Block/TwoSided.lean}
\item[\cref{prop:linear}] \path{exists_linearisation}, \path{thm_linearisation}, in \path{B0207/Block/Linearisation.lean}, \path{P0078/Theorems.lean}
\item[\cref{def:tail}] \path{Similarity}, \path{similarityAct}, \path{similarityMul}, \path{similarityAct_similarityMul}, \path{heisenbergDist_similarityAct}, \path{foelnerPoint}, \path{foelnerBox}, \path{foelnerSet}, \path{TailSpace}, \path{tailPart}, \path{HeadSpace}, \path{headPart}, \path{TailSystem}, in \path{B0207/Averaging/Similarity.lean}, \path{B0207/Divergence/HeadRemoval.lean}, \path{B0207/Lifts/System.lean}
\item[\cref{def:central}] \path{CentralLOneMaps}, in \path{B0207/Recovery/LOneEmbedding.lean}
\item[\cref{prop:tail}] \path{exists_tailSystem}, \path{TailSystem}, \path{TailSystem.exists_centralLOneMaps}, \path{CentralLOneMaps}, in \path{B0207/Lifts/System.lean}, \path{B0207/Main/CentralMaps.lean}, \path{B0207/Recovery/LOneEmbedding.lean}
\item[\cref{def:ultra}] \path{ultraLimit}, \path{tendsto_ultraLimit}, \path{Ultraproduct}, \path{ultraClass}, \path{norm_ultraClass}, \path{inner_ultraClass}, \path{hyperfilterNat}, \path{ultraOf}, \path{ultraMap}, \path{ultraMap_sub}, \path{ultraMap_smul}, \path{norm_ultraMap}, \path{AveragedSpace}, \path{AveragingData}, \path{AveragingData.rowScale}, \path{AveragingData.row}, \path{AveragingData.averaged}, \path{AveragingData.map}, \path{AveragingData.permutation}, in \path{B0207/Ultra/Ultraproduct.lean}, \path{B0207/Ultra/Hilbert.lean}, \path{B0207/Ultra/Sequences.lean}, \path{B0207/Averaging/Equivariant.lean}
\item[\cref{lem:average}] \path{foelner}, \path{exists_foelnerPerm}, \path{AveragingData.norm_averaged_le}, \path{AveragingData.norm_map_sub_le}, \path{AveragingData.le_norm_map_sub}, \path{AveragingData.permutation}, \path{AveragingData.permutation_apply}, \path{AveragingData.transport}, \path{permuteRows}, \path{AveragingData.map_equivariant}, in \path{B0207/Averaging/Similarity.lean}, \path{B0207/Averaging/Equivariant.lean}
\item[\cref{lem:rigid}] \path{EquivariantMapData}, \path{EquivariantMapData.increment}, \path{EquivariantMapData.R_increment}, \path{EquivariantMapData.increment_eq_smul}, \path{EquivariantMapData.map_central}, in \path{B0207/Lifts/Horizontal.lean}, \path{B0207/Divergence/HeadRemoval.lean}
\item[\cref{lem:head}] \path{exists_map_of_ballEmbedsWith}, \path{exists_tail_map}, \path{TailSpace}, in \path{B0207/Divergence/Rescale.lean}, \path{B0207/Divergence/HeadRemoval.lean}
\item[\cref{def:lift}] \path{BlockSum}, \path{PairSum}, \path{BlockLift}, \path{liftValue}, \path{liftPair}, \path{liftAdd}, \path{liftSmul}, \path{liftPermute}, \path{BlockUltra}, \path{PairUltra}, \path{LiftSequence}, \path{IsBoundedLiftSequence}, \path{liftSequenceValue}, \path{liftSequencePair}, \path{pairTransport}, \path{hPart}, \path{ellPart}, in \path{B0207/Lifts/Minimal.lean}, \path{B0207/Lifts/Paths.lean}
\item[\cref{lem:primal}] \path{norm_liftValue_le}, \path{exists_liftValue_eq}, \path{norm_liftPair_sub_sq_le}, \path{minimalLifts}, \path{isBoundedLiftSequence_minimalLifts}, \path{liftSequenceValue_minimalLifts}, \path{tendsto_norm_liftPair_minimalLifts}, \path{minimalPair}, \path{norm_minimalPair}, \path{norm_sub_minimalPair_sq_le}, \path{liftSequencePair_eq_minimalPair}, \path{minimalPair_add}, \path{minimalPair_smul}, \path{minimalPair_transport}, \path{norm_minimalPair_sub_le}, \path{continuous_minimalPair}, in \path{B0207/Lifts/Minimal.lean}
\item[\cref{lem:paths}] \path{TailSystem.scaleCount}, \path{TailSystem.weight}, \path{TailSystem.averaging}, \path{TailSystem.equivariantData}, \path{EquivariantMapData.increment}, \path{TailSystem.referenceLifts}, \path{TailSystem.segmentLift}, \path{TailSystem.pathLift}, \path{TailSystem.isBoundedLiftSequence_pathLift}, \path{TailSystem.liftSequenceValue_pathLift}, \path{TailSystem.referenceHSum}, \path{TailSystem.referenceEllSum}, \path{TailSystem.tendsto_pathLift}, \path{synthesisVector}, \path{yNorm}, \path{weightedEll}, \path{TailSystem.referenceHSum_eq}, \path{TailSystem.referenceEllSum_apply_le}, \path{yNorm_diffPoints_le}, \path{norm_liftValue_sub_le_yNorm}, \path{weightedEll_lift_le}, \path{norm_ellPart_le}, \path{TailSystem.tendsto_norm_liftValue_pathLift_sub}, \path{TailSystem.tendsto_norm_hPart_pathLift_sub}, in \path{B0207/Lifts/System.lean}, \path{B0207/Lifts/Horizontal.lean}, \path{B0207/Lifts/Paths.lean}, \path{B0207/Recovery/Functionals.lean}, \path{B0207/Main/LevelData.lean}, \path{B0207/Main/CentralMaps.lean}
\item[\cref{lem:kernel}] \path{gramMatrix}, \path{scalarKernel}, \path{kernelConstant}, \path{abs_vectorKernel_sub_le}, \path{exists_transfer}, \path{ModelHilbert}, \path{modelVector}, \path{inner_modelVector}, \path{kernelBound}, \path{abs_blockVector_sub_modelVector_le}, \path{exists_model_transfer}, \path{exists_block_transfer}, in \path{B0207/Block/KernelComparison.lean}, \path{B0207/Block/Transfer.lean}, \path{B0207/Block/Model.lean}
\item[\cref{lem:taylor}] \path{abs_sub_le_lipschitz}, \path{scaleFunctional}, \path{abs_taylor_two_le}, \path{partialDerivative}, \path{coefficientVector}, \path{partialSum}, \path{coefficientNorm}, \path{derivativeCoefficient}, \path{norm_derivativeCoefficient_le}, \path{abs_taylor_model_le}, in \path{B0207/Block/Linearisation.lean}, \path{B0207/Block/ScaleFunctional.lean}, \path{B0207/Block/Taylor.lean}, \path{B0207/Block/TaylorBound.lean}
\item[\cref{def:grid}] \path{synthesisVector}, \path{gridBump}, \path{gridShift}, \path{gridWeight}, \path{gridCenter}, \path{gridIndices}, \path{scaledPairings}, \path{lambdaMap}, \path{partitionIndices}, \path{lambdaSize}, in \path{B0207/Recovery/Functionals.lean}, \path{B0207/Recovery/Partition.lean}, \path{B0207/Recovery/LevelMaps.lean}
\item[\cref{lem:deletion}] \path{exists_truncated_functionals}, in \path{B0207/Recovery/Deletion.lean}
\item[\cref{lem:partition}] \path{abs_sub_sum_gridWeight_le}, \path{lambdaSize_le}, \path{sum_inner_le_lambdaSize}, \path{exists_key_constant}, in \path{B0207/Recovery/Partition.lean}, \path{B0207/Recovery/LevelMaps.lean}, \path{B0207/Recovery/LowerBound.lean}, \path{B0207/Recovery/KeyStep.lean}
\item[\cref{lem:level}] \path{exists_centralLOneMaps_of_levels}, \path{CentralLOneMaps}, in \path{B0207/Recovery/SingleLevel.lean}, \path{B0207/Recovery/LOneEmbedding.lean}
\item[\cref{lem:completion}] \path{centralCompletion}, \path{centralCompletion_dyadic}, \path{lOneMaps_of_centralLOneMaps_sharp}, \path{abs_add_abs_le_heisenbergNorm}, \path{eventually_not_ballEmbedsWith_of_centralLOneMaps}, in \path{B0207/Recovery/LOneEmbedding.lean}, \path{P0078/Corollaries.lean}, \path{B0207/Main/Divergence.lean}
\item[\cref{lem:reflexive}] \path{lp_two_completeSpace}, \path{lp_two_separableSpace}, \path{lp_two_inclusionInDoubleDual_surjective}, in \path{P0078/Corollaries.lean}, \path{B0207/Main/Reflexive.lean}
\end{itemize}
\end{small}

\end{document}